\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,pdftitle={The OpenAI proof of Anderson localisation in 2D, adapted to Cauchy disorder}]{hyperref}
\usepackage{tikz,graphicx}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{plain}
\newtheorem*{thmA}{Theorem A}
\newtheorem*{thmB}{Theorem B}

\newcommand{\Z}{\mathbb Z}\newcommand{\R}{\mathbb R}\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}\newcommand{\T}{\mathbb T}
\newcommand{\cF}{\mathfrak F}\newcommand{\HS}{\mathrm{HS}}
\newcommand{\dist}{\operatorname{dist}}\newcommand{\tr}{\operatorname{tr}}
\newcommand{\adj}{\operatorname{adj}}

\renewcommand{\Im}{\operatorname{Im}}\renewcommand{\Re}{\operatorname{Re}}

\title[Anderson localisation in 2D]{The OpenAI proof of Anderson localisation in 2D,\\ adapted to Cauchy disorder}
\author{Sasha Sodin}
\address{Einstein Institute of Mathematics, The Hebrew University of Jerusalem, Edmond J.\ Safra Campus, Givat Ram, Jerusalem 9190401, Israel}
\email{alexander.sodin@mail.huji.ac.il}

\definecolor{ring}{RGB}{50,153,145}
\definecolor{inner}{RGB}{174,71,29}
\definecolor{navy}{RGB}{23,62,91}
\hypersetup{linkcolor=navy,citecolor=navy,urlcolor=navy}
\newcommand{\id}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\diag}{\operatorname{diag}}

\allowdisplaybreaks[2]
\newcommand{\M}{\mathcal M}
\newcommand{\LL}{\mathcal L}
\newcommand{\ii}{\mathrm i}
\newcommand{\norm}[1]{\left\|#1\right\|}
\date{\today}

\begin{document}

\begin{abstract}
For the two-dimensional Lloyd model, the Anderson operator with independent Cauchy potentials of width $g>0$, we prove exponential decay of fractional moments of the Green function and almost sure pure point spectrum. We give two proofs of the fractional-moment bound. The first one, six pages long, uses absorbing annuli. The second gives $\log\xi_s\le C_s/g$ for $0<g\le1$ and $0<s<1$, uniformly in the energy, with a power-law bound on $\xi_s$ near the free band edges. We vary the absorption one site at a time. An entropy estimate weighted by squared displacement allows us to recover the energy from paths of at most three edges.
\end{abstract}

\maketitle

\section{Introduction}

Let $H=\Delta+V$ be the Anderson operator \cite{Anderson} on $\ell^2(\Z^2)$, with $\Delta$ the adjacency operator and $V=\diag(v_x)$, where the $v_x$ are independent identically distributed site potentials. For the orthogonal symmetry class considered here, the scaling theory of Abrahams, Anderson, Licciardello and Ramakrishnan (the ``Gang of Four'') \cite{AALR} predicts absence of diffusion in two dimensions even at arbitrarily weak disorder, with a localisation length exponential in the bare dimensionless conductance. The spectral conjecture (see Simon~\cite[Problem~2]{Simon}) asserts that for $v_x$ uniform on $[-g,g]$ the spectrum is almost surely pure point for every $g>0$.

Localisation at large disorder and near the spectral edges was established by the multiscale analysis of Fr\"ohlich and Spencer \cite{FS} and Fr\"ohlich, Martinelli, Scoppola and Spencer \cite{FMSS}. Aizenman and Molchanov \cite{AM} later developed the fractional-moment method. The main difficulty in two dimensions is to establish localisation in the interior of the free band at weak disorder. The September 2026 OpenAI preprint \cite{OAI}, produced by an AI model, gives a proof for the uniform law throughout $[-4-g,4+g]$. Its argument estimates the effective diffusion coefficient as the absorption is gradually reduced. Here we adapt this approach to obtain quantitative bounds on the localisation length, uniform in the energy.

In this note we focus on the Lloyd model \cite{Lloyd}, in which the site potentials have the Cauchy density $g/(\pi(v^2+g^2))$. At a fixed regular energy in the interior of the free band (that is, $E\in(-4,4)\setminus\{0\}$), the bare conductance is expected to be of order $g^{-1}$, so the scaling prediction is
\[
 \log\xi(E,g)\asymp g^{-1},\qquad g\downarrow0.
\]
This heuristic prediction is not intended to be uniform up to the band edges.

The Cauchy law simplifies the argument of \cite{OAI}, since averaging over part of the random potential is equivalent, at the level of the mean Green function, to adding an imaginary part to the spectral parameter. The proof of the fractional-moment estimate in Part~I occupies six pages, compared with 74 pages in \cite{OAI}. This count excludes the introductions, the quantitative improvement and the spectral averaging argument.

Cauchy disorder is also used in the joint work with M.~Lohmann \cite{LS}, on the Lloyd model on a strip of width $W$. There it is proved that the smallest non-negative Lyapunov exponent is at least $c\min(g,1)/W$, uniformly in the energy and in the transverse matrix. Thus the localisation length is at most $CW/\min(g,1)$.

We give two proofs of the decrease of conductivity. The first uses a logarithmic cutoff in an annulus and leads to Theorem~A. The second measures fluctuations of the local drift and yields Theorem~B. The passage from small conductivity to exponential decay is common to both proofs.

Let $H_N$ be the same operator on the torus $\T_N=(\Z/N\Z)^2$. Put $\bar g=\min(g,1)$ and let $\dist$ denote the maximum-norm distance on the torus.

\begin{thmA}
For every $s\in(0,1)$ there is a constant $C_s$ such that, with $\xi=\exp\exp\exp(C_s/{\bar g}^2)$,
\[
\E\,\big|(H_N-E)^{-1}(x,y)\big|^{s}\le\xi\,e^{-\dist(x,y)/\xi}
\]
for all $g>0$, $E\in\R$, $N\ge N_0(g,s)$ and $x,y\in\T_N$.

In particular, for every $g>0$, almost surely $H$ has a complete orthonormal set of eigenvectors.
\end{thmA}

The infinite-volume assertion is deduced from the fractional-moment estimate at the end of Section~\ref{sec:decay}.

\begin{thmB}
Let $0<s<1$ and $d(E)=(4-|E|)_+$. In the fractional-moment estimate of Theorem~A one may take
\[
 \log\xi_s(E,g)\le C_s\left(\log\frac{e}{\bar g}+\frac{d(E)}{\bar g}\right).
\]
In particular $\log\xi_s(E,g)\le C_s/\bar g$ uniformly in $E$.
For $d(E)\le\bar g$ one may take $\xi_s(E,g)=C_s\bar g^{-2}[\log(e/\bar g)]^{C_s}$.
\end{thmB}

The uniform upper bound has the order predicted for $\log\xi$ at a fixed regular energy in the interior of the band. The argument gives no matching lower bound.

Some of the simplifications made here can also be implemented for other distributions of the potential, including the uniform and the Gaussian ones. We do not pursue this here.

\section{Outline of the proof}\label{idea}

Let $L_\mu^2$ denote the mean square displacement up to absorption at rate $\mu$. Since the time to absorption is of order $1/\mu$, the natural measure of diffusion is $\mu L_\mu^2$. We show that the associated conductivity can be made arbitrarily small at a positive $\mu$ independent of the volume. The proofs of Theorems A and B differ in how they quantify this decrease. The key simplification is that the Cauchy law allows the absorption to be identified with the imaginary part of the spectral parameter.

\smallskip\noindent\textbf{Partial averaging.}
Widths of independent Cauchy variables add under convolution. Write $v_x=X_x(g)$, where the $X_x$ are independent Cauchy processes starting at zero, with increments of width equal to the time increment. Only finitely many times are needed. At imaginary part $\mu$ we retain the potential of width $g-\mu$ and set
\[
 G_\mu=\big(\Delta+X(g-\mu)-E-\ii\mu\big)^{-1}.
\]
Thus $G_g$ is the free resolvent at $E+\ii g$ and $G_0$ is the random resolvent at real energy. For $0<\mu'<\mu$, the conditional mean of $G_{\mu'}$ given the potential revealed at $\mu$ is $G_\mu$. This follows from the Poisson formula for bounded holomorphic functions in the lower half-plane,
\[
 \int_\R \chi(v)\frac{a\,dv}{\pi(v^2+a^2)}=\chi(-\ii a),\qquad a=\mu-\mu'.
\]
The formula applies separately at each site, so we may decrease the imaginary part at different rates at different sites.

\smallskip\noindent\textbf{Renormalisation of diffusion.}
For constant $\mu>0$, the intensity at $y$ due to a source at $0$ is $|G_\mu(0,y)|^2$. Normalising the mean intensity gives the mean square displacement
\[
 L_\mu^2=\frac{\sum_y r_y^2\,\E|G_\mu(0,y)|^2}
                   {\sum_y \E|G_\mu(0,y)|^2},
\]
where $r_y$ denotes the chord distance from the origin defined in Section~\ref{screen}. In a diffusive regime with diffusion coefficient $D$ one expects $L_\mu^2$ to be of order $D/\mu$. Ward's identity and partial averaging give
\[
 \mu\sum_y \E|G_\mu(0,y)|^2=\E\Im G_\mu(0,0)=\Im G_g(0,0).
\]
Thus the conductivity
\[
 \sigma(\mu)=2\mu^2\sum_y r_y^2\,\E|G_\mu(0,y)|^2
            =2\Im G_g(0,0)\,\mu L_\mu^2
\]
differs from $\mu L_\mu^2$ by a factor independent of $\mu$. We estimate $\sigma$ directly.

\smallskip\noindent\textbf{Proof of Theorem~A.}
\begin{enumerate}
\item \emph{Monotonicity.} As in \cite{OAI}, write $N^2\sigma$ as the expected energy of the coordinate function, with weights $4\mu^2|G_\mu(x,y)|^2$ on pairs of distinct sites. For the Cauchy law, removing the absorption at a single site and averaging gives exactly the minimum of the old energy over the value of the function at that site (Lemma~\ref{mono}).
\item \emph{Strict decrease.} If the energy hardly decreases, its first variation under a dilation of a square must be small. The energy inside the square must then nearly cancel against a boundary term. Following \cite{OAI}, we surround the square by an absorbing annulus to suppress this term. The two-dimensional estimate is that a logarithmic cutoff between radii $R$ and $MR$ has energy $O(1/\log M)$. It bounds the effect of the added absorption and allows us to transfer the estimate back by Cauchy averaging (Section~\ref{sec:step}).
\item \emph{Exponential decay.} It suffices to make $\sigma(\nu)$ small at one positive $\nu$. The fractional moment then decreases by a fixed factor over each additional distance of order $\nu^{-1}$ (Section~\ref{sec:decay}).
\end{enumerate}

\noindent\textbf{Proof of Theorem~B.}
Section~\ref{sec:step} is the central step of Part~I. Part~II replaces this step with a sharper estimate. The conditional expected energy loss at a site is proportional to the square of the mean displacement from that site. We estimate the fluctuations of this mean under successive changes of the imaginary part at individual sites. Choosing the sites according to the current mean square displacement allows us to work at length scales with a fixed ratio.

The quantitative point is that reducing an upper bound $Y\ge1$ on conductivity to $Y/2$ takes only $O(Y)$ logarithmic scales. To see the difficulty, think of the normalised squared entries of a row of the resolvent as a jump distribution. A small loss of energy means that the mean jump is small. Varying the absorption gives further information on pairs and on paths of length two and three. We still need to show that these short paths detect a fixed fraction of the energy.

For this we sample two neighbours of the same site. We follow the entropy of the jump distribution relative to the local masses, weighting each jump by its squared length. The resulting estimate shows that many pairs of well-separated neighbours have comparable transition densities and that the edge joining them has sufficiently large density. These triangles give the required test in Section~\ref{conclude}.

Between reductions we leave thin strips at the original absorption, keeping distant cells nearly independent. At each restart only a subgrid of these strips is retained. The numbers of scales then add up to a geometric sum of order $\bar g^{-1}$.

\subsection*{Notation}
We write $x\sim y$ for nearest neighbours, $|x-y|$ for shortest Euclidean distance on the torus, $\dist$ for maximum-norm distance, and $\Lambda_r(x)=\{y:\dist(x,y)\le r\}$. A restriction deletes edges crossing its boundary. Matrix blocks have their row set first. The symbols $\mathord{}^*,{}^\top$ denote adjoint and transpose, $\|\cdot\|,\|\cdot\|_{\HS}$ the operator and Hilbert--Schmidt norms. We identify functions with diagonal matrices and write $\id_I$ for an indicator or projection. Constants $C,c>0$ may change from line to line. The lower bounds on $N$ are uniform in $E$.

\clearpage
\part{Proof of Theorem A}\label{part1}

\section{Removing absorption}\label{transfer}
Fix $E\in\R$ and use the processes of Section~\ref{idea}. For $0\le m\le g$ put
\[
 D_m=\Delta+\diag(X_x(g-m(x)))-E,\qquad G_m=(D_m-\ii m)^{-1}.
\]
This inverse exists almost surely, also on restrictions. A null vector must vanish where $m>0$ by taking imaginary parts. On the remaining sites the restricted determinant is a polynomial in independent continuous variables, with coefficient one on their product. The zero set is null by successively conditioning on one variable.

Write $\cF(m)$ for the information revealed up to times $g-m(x)$. To pass to $0<{}m'\le m$ add $(m-m')(w+\ii)$ to the diagonal of $G_m^{-1}$, with independent standard Cauchy variables $w_x$. The new inverse is holomorphic and bounded by $1/\min m'$ in the lower half-planes. Setting all $w_x=-\ii$ thus gives, for any polynomial $p$ in the matrix entries,
\begin{equation}\label{lloyd}
 \E\big(p(G_{m'})\mid\cF(m)\big)=p(G_m),\qquad
 \E\Im G_{m'}(x,x)=\Im G_g(x,x)\le 1/g .
\end{equation}

\subsection{The energy}
Ward's identity $G_m-G_m^*=2\ii G_m mG_m^*$ gives
\begin{equation}\label{ward}
 \sum_y m(y)|G_m(x,y)|^2=\Im G_m(x,x),\qquad
 U_m=I+2\ii\sqrt m G_m\sqrt m\quad\text{unitary}.
\end{equation}
Thus $\|\sqrt m G_m\sqrt m\|\le1$ and $P_m(x,y)=|U_m(x,y)|^2$ is a symmetric transition matrix. For a real vector-valued function $f$ put
\[
 Q_m(f)=\tfrac12\sum_{x,y}P_m(x,y)|f_x-f_y|^2,\qquad
 b_x(f)=\sum_y P_m(x,y)(f_x-f_y).
\]
The derivative of $Q_m(f+t\dot f)$ at $t=0$ is $2\sum_x\dot f_x\cdot b_x(f)$.

\subsection{The freedom to change the test function}\label{update}
Split $m$ into the part $m'$ we keep and the part $m-m'$ we remove. Denote the two sets of nonzero parts by $\mathcal K,\mathcal R$, respectively. A part $a$ at $x_a$ of strength $s_a$ gives a row $J_{ax}=\sqrt{s_a}\,\id_{x=x_a}$. Since $J^*J=m$,
\[
 U=I+2\ii JG_mJ^*
\]
is again symmetric and unitary. Write $Q(F)$ for its energy with weights $|U_{ab}|^2$. Giving both parts at $x$ the value $f_x$ recovers $Q_m(f)$.

Adding $J_\mathcal R^*\diag(w+\ii)J_\mathcal R$ to the inverse resolvent gives the new matrix on $\mathcal K$,
\begin{equation}\label{phase}
 U'=U_{\mathcal K \mathcal K}+U_{\mathcal K \mathcal R}(Z-U_{\mathcal R \mathcal R})^{-1}U_{\mathcal R\mathcal K},\qquad
 Z_{aa}=\frac{w_a-\ii}{w_a+\ii}.
\end{equation}
Indeed $\diag(w+\ii)^{-1}+J_\mathcal R G_mJ_\mathcal R^*=(U_{\mathcal R \mathcal R}-Z)/(2\ii)$, so this is the matrix inversion formula. The substitution $w=\cot(\theta/2)$ gives independent uniform phases on the diagonal of $Z$.

\begin{lemma}\label{mono}
Let $0\le m'\le m$. Keeping the values $f$ on $\mathcal K$, we may assign arbitrary values on $\mathcal R$, known at field $m$. Then
\[
 \E\big(Q_{m'}(f)\mid\cF(m)\big)\le Q(F).
\]
In particular $\E Q_{m'}(f)\le\E Q_m(f)$ for fixed $f$, by taking $F_a=f_{x_a}$ on all parts.
\end{lemma}
\begin{proof}
Remove one part $a$ at a time. Put $P_{jk}=|U_{jk}|^2$ and $t=1-P_{aa}$. If $t=0$ the part is isolated. Otherwise $(Z_{aa}-U_{aa})^{-1}$ has mean zero and mean square $1/t$ by the geometric series. Thus the mean new weight for $j,k\ne a$ is $P_{jk}+P_{ja}P_{ak}/t$. Translating so $F_a=0$, unitarity gives $Q(F)=\sum_j|F_j|^2-\sum_{j,k}P_{jk}F_j\cdot F_k$, and likewise for the new energy $Q'$. Hence, restoring $F_a$,
\begin{equation}\label{singleloss}
 Q(F)-\E Q'=t^{-1}\left|\sum_{j\ne a}P_{aj}(F_j-F_a)\right|^2 ,
\end{equation}
where the average is over the removed phase. This is the loss obtained by minimising over $F_a$. Iterating proves the lemma.
\end{proof}

\section{Conductivity and locality}\label{screen}
Use periodic coordinates to avoid a jump at the seam of the torus. Put
\[
 f=(f_1,f_2),\qquad f_j(x)=\frac{N}{2\pi}(\cos(2\pi x_j/N),\sin(2\pi x_j/N)),
 \qquad \sigma(m)=N^{-2}\E Q_m(f).
\]
Then $r_y=|f_y-f_0|$ and $(2/\pi)|x-y|\le |f_x-f_y|\le |x-y|$. For $m\le\bar g$ and deterministic $\chi$, Lemma~\ref{mono} gives
\begin{equation}\label{rough}
 \E Q_m(\chi)\le\E Q_{\bar g}(\chi)\le C\bar g^{-2}\sum_{x\sim y}|\chi_x-\chi_y|^2,
 \qquad \sigma(m)\le C\bar g^{-2}.
\end{equation}
Indeed $Q_{\bar g}(\chi)=2\bar g^2\|[\chi,G_{\bar g}]\|_{\HS}^2$ and
$[\chi,G_{\bar g}]=-G_{\bar g}[\chi,\Delta]G_{\bar g}$, with $\|G_{\bar g}\|\le1/\bar g$. Sum over components for vector values.

\subsection{Crossing an absorbing region}
Let $0<m\le1$. If $|\rho(x)-\rho(y)|\le\min(m(x),m(y))/16$ on every edge, then
\begin{equation}\label{row}
 \|e^\rho\sqrt m G_m\sqrt m e^{-\rho}\|\le 2.
\end{equation}
Indeed the inverse before conjugation is $m^{-1/2}D_m m^{-1/2}-\ii I$. Conjugation changes only the hopping entries, each by at most $1/8$ since $|e^t-1|\le 2|t|$ for $|t|\le1/16$. The perturbation has norm at most $1/2$ by Cauchy--Schwarz applied to its row and column sums. Now use the Neumann series.

\subsection{Energy inside a square}
At constant absorption $\mu$ the energy per site has mean $\sigma(\mu)$ by translation invariance. The following local version will let us use this fact even after the absorption outside a square has changed.

\begin{lemma}\label{locality}
Suppose $0<m\le1$ and $m=\mu$ on $\Lambda_{2a+1}(x)$, $1\le a<N/8$. Then
\[
 2\mu^2\sum_{y\in\Lambda_a(x)}|G_m(x,y)|^2|f_x-f_y|^2
 =\widehat e_x+O\big((a^2\mu^{-1}+\mu^{-2})e^{-c\mu a}\big),
\]
where $0\le\widehat e_x\le Ca^2$ is the same sum with the resolvent restricted to $\Lambda_{2a}(x)$. At constant absorption the estimate holds also with the sum on the left extended to the torus.
\end{lemma}
\begin{proof}
Use \eqref{row} with $\rho(y)=\mu\min(\dist(x,y),2a+1)/16$. The row from $x$ on the exterior neighbours of the restricted square has norm at most $2\mu^{-1}e^{-c\mu a}$. Cutting the boundary edges therefore changes the row inside by at most $8\mu^{-2}e^{-c\mu a}$ by the resolvent identity. Both rows inside have norm at most $1/\mu$, giving the estimate by Cauchy--Schwarz. At constant absorption omit the truncation of $\rho$ to bound the tail by $C\mu^{-2}e^{-c\mu a}$.
\end{proof}

\section{Decrease of the conductivity}\label{sec:step}

\begin{proposition}\label{loose}
For each $0<\eps<1$ there is a deterministic $0<\nu\le\bar g$ with
$\log\log(1/\nu)\le\exp(C_\eps/\bar g^2)$ and $\sigma(\nu)\le\eps$ at every energy on all sufficiently large tori.
\end{proposition}

\begin{proof}
Take $M=\lceil\exp(A_\eps/\bar g^2)\rceil$ with $A_\eps$ large. For an integer $n\ge M$ put
\[
 \mu=n^{-1},\qquad R=n^8,\qquad \mu'=R^{-3},\qquad L=M^2R .
\]
Our aim is to show that if $\sigma(\mu)\ge\eps$, passing to $\mu'$ decreases the conductivity by at least $M^{-10}$, independently of $n$. We need $R$ large enough to average the energy inside a square, and $\mu'$ small enough that the residual absorption $\mu' L^2$ per grid cell is negligible. The powers above are chosen for convenience.

\medskip\noindent\textbf{1. Varying the coordinates.}
For $N\ge100L$ take squares $I_o=\Lambda_R(o)$ on a product grid with spacings between $L$ and $2L$. Lower the absorption to $\mu'$ off the squares, keeping $\mu$ on them. Call this field $m$. In each square $I=I_o$ use coordinates $F=(f-f_o)/R$ and put
\[
 H_o=\sum_{x\in I} F_x\cdot b_x(F)
 =\tfrac12\sum_{x,y\in I}P_m(x,y)|F_x-F_y|^2
  +\sum_{x\in I,\,y\notin I}P_m(x,y)F_x\cdot(F_x-F_y).
\]
Thus $2R^2H_o$ is the derivative of the energy when we dilate the coordinates about $f_o$ inside $I$. The first term is the interior energy. The boundary term can have either sign. We claim that
\begin{equation}\label{virial}
 \E|H_o|\ge c\eps .
\end{equation}

To see why this suffices, lower the absorption on the squares to $\mu'$ as well. By Lemma~\ref{mono} the quadratic form
\[
 \mathcal B(G)=\E Q(G)-\E Q_{\mu'}(G_{\mathcal K})
\]
on square-integrable $\cF(m)$-measurable functions of the split parts is nonnegative. Give both parts the value $f_x$ and let $\Phi$ be zero on the retained parts and $\operatorname{sgn}(H_o)(f_x-f_o)$ on the part removed at $x\in I_o$. Since the removed fraction is $1-\mu'/\mu$, polarisation and Cauchy--Schwarz give
\[
 (1-\mu'/\mu)R^2\sum_o\E|H_o|
 =\mathcal B(f,\Phi)
 \le N\sqrt{\big(\sigma(\mu)-\sigma(\mu')\big)\E Q(\Phi)},
\]
where we used $\sigma(m)\le\sigma(\mu)$. Between removed parts $|\Phi_x-\Phi_y|\le |f_x-f_y|$ by equality within a square and separation otherwise. For pairs meeting a retained part use $|\Phi|\le2R$ and sum from that part by Ward. By \eqref{lloyd},
\[
 \E Q(\Phi)\le N^2\sigma(\mu)+16R^2\mu'\sum_y\E\Im G_m(y,y)
 \le 2N^2\sigma(\mu),
\]
since $16/(Rg)\le\eps\le\sigma(\mu)$. There are at least $N^2/(4L^2)$ squares. Thus \eqref{virial} and \eqref{rough} give
\[
 \sigma(\mu)-\sigma(\mu')\ge c\eps^2\bar g^2(R/L)^4
 =c\eps^2\bar g^2 M^{-8}\ge M^{-10}
\]
for our choice of $M$.

\medskip\noindent\textbf{2. Suppressing the boundary term.}
Fix one square. To estimate $H_o$ restore absorption $\mu$ on the annulus
\[
 \mathcal A=\{MR\le r\le 2MR\},\qquad r=\dist(\cdot,o).
\]
The annulus separates $I$ from the other squares. We shall average over the potential on it, keeping track of the error made in doing so. Write $m_+=m+(\mu-\mu')\id_{\mathcal A}$ and let
$W=\mathbf 1+2\ii\sqrt m G_{m_+}\sqrt m$ be the block on the retained parts. This is a symmetric contraction. Put
\begin{align*}
 X&=\tfrac12\sum_{x,y\in I}|W_{yx}|^2|F_x-F_y|^2,\\
 B&=\sum_{x\in I,\,y\notin I}|W_{yx}|^2(1+|F_y|^2),\\
 \mathcal T&=\tr(\mathbf 1-W^*W)
 =4\sum_{x,y}m(x)(m_+-m)(y)|G_{m_+}(y,x)|^2 .
\end{align*}
Thus $X$ is the interior energy with the annulus present, $B$ bounds the boundary term up to a constant, and $\mathcal T$ is the total transmission into the added absorption.

We show that on $\mathcal T\le1/2$,
\begin{equation}\label{comparison}
 \E(|H_o|\mid\cF(m_+))\ge cX-C(B+\mathcal T).
\end{equation}
Write $\E_+$ for conditional expectation given $\cF(m_+)$, $U=U_m$ and $\vartheta=\det U$. Since $\vartheta U^*=\adj(U)$ is polynomial in $U$, \eqref{lloyd} gives
\[
 \E_+U=W,\qquad \E_+\vartheta=\det W,\qquad \E_+(\vartheta U^*)=\adj(W).
\]
Unitarity gives $\E_+\|U-W\|_{\HS}^2=\mathcal T$. Also $\E_+|\vartheta-\det W|^2=1-|\det W|^2\le \mathcal T$ by taking the product of the eigenvalues of $W^*W$ in $[0,1]$. Hence by Cauchy--Schwarz
\[
 \|\adj(W)-(\det W)W^*\|_{\HS}
 =\|\E_+[(\vartheta-\det W)(U-W)^*]\|_{\HS}\le \mathcal T .
\]
For each component $q$ of $F$, the diagonal of $U^*[U,q]$ is $b(q)$. Applying \eqref{lloyd} to the polynomial $\vartheta H_o$ gives
\[
 \E_+(\vartheta H_o)=\sum_q\tr\big(\id_I q\,\adj(W)[W,q]\big).
\]
Replacing $\adj(W)$ by $(\det W)W^*$ gives $(\det W)(X+O(B))$ by symmetry. Since $|F|\le2$ on $I$, the error is at most
$C\mathcal T(\sum_q\|[W,q]\id_I\|_{\HS}^2)^{1/2}\le C\mathcal T\sqrt{X+B}$.
Now $\E_+|H_o|\ge|\E_+(\vartheta H_o)|$ and $|\det W|\ge1/\sqrt2$ on $\mathcal T\le1/2$.
This proves \eqref{comparison}.

\medskip\noindent\textbf{3. Estimating the three terms.}
We first bound $\mathcal T$. This is where we use dimension two. Take $\phi$ equal to one on $\mathcal A$, zero for $r\le R$ and $r\ge L/4$, and linear in $\log r$ in between (Figure~\ref{fig:ann}). Its lattice energy is $O(1/\log M)$ since each layer has $O(r)$ edges with differences $O(1/(r\log M))$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.74,every node/.style={font=\footnotesize}]
\draw[densely dashed] (-2.8,-2.8) rectangle (2.8,2.8);
\fill[ring!42] (-2.2,-2.2) rectangle (2.2,2.2);
\fill[white] (-1.55,-1.55) rectangle (1.55,1.55);
\fill[inner!40] (-.8,-.8) rectangle (.8,.8);
\node at (0,0) {$I$};
\node at (0,1.85) {$\mathcal A$};
\node at (0,-2.5) {$m=\mu'$};
\draw[->] (4,-1.25) -- (13,-1.25) node[right] {$\log r$};
\draw[->] (4,-1.25) -- (4,1.95) node[above] {$\phi$};
\draw[thick,navy] (4,-1.25)--(4.85,-1.25)--(7.65,1.25)--(9.15,1.25)--(11.95,-1.25)--(12.6,-1.25);
\draw[dashed,black!50] (4,1.25)node[left,black]{$1$}--(7.65,1.25)--(7.65,-1.25) (9.15,1.25)--(9.15,-1.25);
\foreach \x/\lab in {4.85/R,7.65/MR,9.15/2MR,11.95/{L/4}}
{\draw (\x,-1.17)--(\x,-1.34)node[below]{$\lab$};}
\end{tikzpicture}
\caption{Only the green annulus changes absorption. The cutoff $\phi$ equals one there and vanishes on $I$ and beyond the dashed square of radius $L/4$.}\label{fig:ann}
\end{figure}

\smallskip\noindent\emph{Transmission into the annulus.} In $\mathcal T$ the pairs with $\phi(x)=0$ contribute at most $Q_{m_+}(\phi)$ since $\phi(y)=1$ on $\mathcal A$. All remaining $x$ have $m(x)=\mu'$, so Ward, \eqref{lloyd} and \eqref{rough} give
\[
 \E \mathcal T\le \frac{C}{\bar g^2\log M}+C\mu'L^2/g\le C/A_\eps+Cn^{-3}.
\]
\smallskip\noindent\emph{The boundary term.} The same Ward bound at $y$ controls $B$ for $r(y)\le2MR$, since there $m(y)=\mu'$ outside $I$ and $|F_y|\le CM$. This costs at most $CM^4R^2\mu'/g\le Cn^{-3}$ in expectation. Beyond the annulus apply \eqref{row} with
\[
 16\rho=\mu\min\{(r-MR)_+,MR\}+\mu'(r-2MR)_+ .
\]
For $r>2MR$ we have $(1+|F|^2)e^{-2\rho}\le C(M^2+(\mu'R)^{-2})e^{-c\mu MR}$ since $|F|\le2r/R$. Even summed over $O(R^2)$ sources this tends to zero.

\smallskip\noindent\emph{The interior energy.} Deep inside $I$ the annulus has negligible effect. With $a=n^2$ and $S=\Lambda_{R/2}(o)$, Lemma~\ref{locality} applied to $m_+$ and to constant $\mu$ gives
\[
 X\ge R^{-2}\sum_{x\in S}\widehat e_x-o(1),\qquad
 \E\widehat e_x=\sigma(\mu)+o(1).
\]
Each $\widehat e_x$ is bounded by $Ca^2$ and independent of $\widehat e_y$ for $\dist(x,y)>4a$. Thus only $O(R^2a^2)$ covariances contribute, and the variance of the normalised sum is $O(a^6/R^2)=O(n^{-4})$.

\smallskip\noindent By Markov's inequality applied to the squared deviation and to $\mathcal T+B$, with probability at least $1/2$ we have $X\ge\eps/2$ and $\mathcal T+B\le c_0\eps$ for any fixed small $c_0$ once $A_\eps$ is large enough. Now \eqref{comparison} gives \eqref{virial}.

\smallskip\noindent Start at $n=M$ and replace $n$ by $n^{24}$ at each step. By \eqref{rough} and monotonicity, $k=M^{12}$ steps suffice since $kM^{-10}>C\bar g^{-2}$. Taking $\nu=M^{-24^k}$ gives $\log\log(1/\nu)=k\log24+\log\log M$ as claimed.
\end{proof}

\section{From small conductivity to fractional moments}\label{sec:decay}

For $0<\nu\le\bar g$ and $N\ge C_s/\nu$, $\sigma(\nu)\le\varepsilon_0(s)$ suffices for $\xi=C_s/\nu$. The following circle average replaces the use in \cite{OAI} of the weak $L^1$ estimate of Aizenman et al.~\cite[Lemma~3.1]{AENSS}.

\begin{lemma}[Circle average]\label{circle}
For a contraction $T$, a row $P$, a matrix $Q$ of compatible sizes and $0<s<1$,
\[
 \int_0^{2\pi}\|P(I-e^{\ii\theta}T)^{-1}Q\|_{\HS}^s\frac{d\theta}{2\pi}
 \le C_s\|P\|_{\HS}^s\|Q\|_{\HS}^s .
\]
\end{lemma}
\begin{proof}
Put $R_z=(I-zT)^{-1}$. For $|z|<1$ and $u\ne0$, $F(z)=u^*R_z u$ has positive real part, as is seen by writing $u=(I-zT)v$. Since $|F|^s\cos(\pi s/2)\le\Re(F^s)$, the mean-value property and Fatou give a circle average of $|F|^s$ at most $C_s\|u\|^{2s}$. Polarisation on unit vectors and rescaling give the bound $C_s\|u\|^s\|v\|^s$ for $|u^*R_z v|^s$. Take $u=P^*$ and $v=Qh$ with $h$ a standard complex Gaussian vector. For any row $B$, $\E|Bh|^s=\E|h_1|^s\|B\|_{\HS}^s$ and $\E\|Qh\|^s\le\|Q\|_{\HS}^s$, proving the lemma.
\end{proof}

\paragraph*{\textbf{Step 1. Inserting an absorbing annulus.}}
Put $R=\lceil 2/\nu\rceil$, $N\ge100R$, and $G^A=G_{\nu\id_A}$. Let
\[
 F_N(r)=\sup\E\|\nu G^A(Y,X)\|_{\HS}^s ,
\]
where the supremum runs over $X,Y\subset A\subset\T_N$ with $\dist(X,Y)\ge r$, $X$ nonempty and contained in a square $\Lambda_R(x)$, and $Y$ a singleton. We take an empty supremum to be zero. Since there is only one row, $F_N(r)\le1$ by \eqref{ward}.

Fix such sets with $r\ge10R$. Put $d=\dist(\cdot,x)$ and
\[
 \mathcal C=\{2R\le d\le4R\},\quad A'=A\cup\mathcal C,\quad G=G^{A'},
 \qquad U=\nu\|G(\mathcal C,X)\|_{\HS},\quad V=\nu\|G(Y,\mathcal C)\|_{\HS}.
\]
We claim that transmission from $X$ to $Y$ is bounded in terms of transmission to the annulus from the two sides (Figure~\ref{fig:barrier}),
\begin{equation}\label{product}
 \E\|\nu G^A(Y,X)\|_{\HS}^s\le C_s\,\E U^s\,\E V^s.
\end{equation}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.56,every node/.style={font=\scriptsize}]
\fill[ring!42] (-4,-4) rectangle (4,4);
\fill[white] (-2,-2) rectangle (2,2);
\fill[inner!35] (-1,-1) rectangle (1,1);
\draw[densely dashed,black!75] (-3,-3) rectangle (3,3);
\fill[inner] (11,0) circle (3pt);
\node at (0,0.45) {$X$};
\fill (0,-0.3) circle (1.6pt); \node[anchor=west,inner sep=1.5pt] at (0,-0.3) {$x$};
\node[above] at (11,.12) {$Y$};
\node at (-3.5,3.5) {$\mathcal C$};
\node[anchor=south west,inner sep=1pt,black!75] at (-3,3.05) {$\partial\Lambda_{3R}$};
\draw[->,thick] (1.05,0.55) -- (2.45,0.55) node[midway,above,inner sep=1pt] {$U$};
\draw[->,thick] (3.55,-0.55) -- (10.9,-0.12) node[midway,below,inner sep=1.5pt] {$V$};

\draw (0,-5) -- (4.2,-5);
\foreach \x/\l in {0/x,1/R,2/2R,3/3R,4/4R}{\draw (\x,-5.12) -- (\x,-4.88); \node[anchor=north,inner sep=1.5pt] at (\x,-5.12) {$\l$};}
\node[anchor=west] at (5.2,-5) {$\operatorname{dist}(\cdot,x)$\quad $\operatorname{dist}(X,Y)\ge r\ge10R$};
\end{tikzpicture}
\caption{The absorbing annulus $\mathcal C$ separates $X$ from $Y$. The dashed square is the cut used to estimate $U$ and $V$ by independent quantities.}\label{fig:barrier}
\end{figure}

\paragraph*{\textbf{Step 2. Removing the annulus.}}
For $J=\mathcal C\setminus A$ and the scattering matrix $\mathcal S$ of $G$, \eqref{phase} gives
\[
 2\ii\nu G^A(Y,X)=2\ii\nu G(Y,X)
 +\mathcal S_{YJ}(Z-\mathcal S_{JJ})^{-1}\mathcal S_{JX}.
\]
The second term has conditional $s$-moment at most $C_s(UV)^s$. Indeed rotating all phases by the same independent uniform phase preserves their joint law. Since
\[
 (e^{\ii\theta} Z-\mathcal S_{JJ})^{-1}
 =(I-e^{-\ii\theta}Z^*\mathcal S_{JJ})^{-1}e^{-\ii\theta}Z^*,
\]
apply Lemma~\ref{circle} with $T=Z^*\mathcal S_{JJ}$, $P=\mathcal S_{YJ}$ and $Q=Z^*\mathcal S_{JX}$. The two outer norms are at most $2V$ and $2U$.

\paragraph*{\textbf{Step 3. Cutting the annulus.}}
Delete the edges leaving $\Lambda_{3R}(x)$ and denote the resulting resolvent by $G^0$. The corresponding $U^0,V^0$ are independent. We show
\[
 U\asymp U^0,\qquad V\asymp V^0,\qquad \nu\|G(Y,X)\|_{\HS}\le C V U^0 .
\]
For $T=X,Y$ respectively take $\eta=(3R-d)/R$ or $(d-3R-1)/(R-1)$, clipped to $[0,1]$. Then $\eta=1$ on $T$ and vanishes at both ends of every deleted edge. Thus
\[
 (\eta G^0-G)\id_T=G[\Delta,\eta]G^0\id_T,\qquad
 \|[\Delta,\eta]\|\le C/R .
\]
The commutator is supported on $\mathcal C\times\mathcal C$. Taking rows in $\mathcal C$ and using $\|\nu G(\mathcal C,\mathcal C)\|\le1$ gives $U\le(1+C/(\nu R))U^0$ and likewise for $V$. Interchanging $G,G^0$ gives the reverse bounds. Taking $T=X$ and rows in $Y$ gives
\[
 \nu\|G(Y,X)\|_{\HS}
 \le \nu\|G(Y,\mathcal C)\|_{\HS}\,\|[\Delta,\eta]\|\,
         \|G^0(\mathcal C,X)\|_{\HS}
 \le \frac{C}{\nu R} V U^0 .
\]
Thus both terms are controlled in $s$-moment by $C_s\E[(U^0V^0)^s]$, proving \eqref{product} by independence.

\paragraph*{\textbf{Step 4. Iterating the estimate.}}
The cutoff $\chi=\min(1,(2-d/R)_+)$ equals one on $X$ and zero on $\mathcal C$. Hence
\[
 4\E U^2\le\E Q_{\nu\id_{A'}}(\chi)\le\E Q_\nu(\chi)\le C\sigma(\nu).
\]
Indeed for each nonzero summand one endpoint lies in $\Lambda_{2R}(x)$ and $|\chi_z-\chi_w|\le C|f_z-f_w|/R$. By translation invariance the $O(R^2)$ starting points cancel the factor $R^{-2}$. Covering $\mathcal C$ by sixteen squares of radius $R$ gives $\E V^s\le16F_N(r-5R)$ by subadditivity. Indeed intersect each covering square with $\mathcal C$ and use $\dist(Y,\mathcal C)\ge r-5R$, since $X$ is nonempty. Thus for $\sigma(\nu)\le\varepsilon_0(s)$ sufficiently small,
\[
 F_N(r)\le C_s\sigma(\nu)^{s/2}F_N(r-5R)\le\tfrac12 F_N(r-5R)
 \qquad(r\ge10R).
\]

\paragraph*{\textbf{Step 5. Removing absorption at the endpoints.}}
Start with $A=\{x,y\}$. Removing absorption at $z\in A$ multiplies column $z$ of the current resolvent by
\[
 \frac1{1+\nu(w+\ii)G(z,z)}
 =\frac{1-Z}{U_{zz}-Z},\qquad Z=\frac{w-\ii}{w+\ii},
\]
by the rank-one inverse formula. Its conditional $s$-moment is bounded by $C_s$ by Lemma~\ref{circle}. Remove $y$ and then $x$, using symmetry, or just one site if $x=y$. Iteration from $F_N\le1$ gives
\[
 \E|(H_N-E)^{-1}(x,y)|^s\le C_s\nu^{-s}F_N(\dist(x,y))
 \le C_s\nu^{-s}2^{-\dist(x,y)/(5R)} .
\]
Since $s<1$ and $R\le3/\nu$, we may take $\xi=C_s/\nu$. Proposition~\ref{loose} with $\eps=\varepsilon_0(s)$ now proves the fractional-moment assertion of Theorem~A.

\paragraph*{\textbf{Passage to infinite volume.}}
Fix $x$ and couple the tori to $H$ by restricting the potential to increasing squares centred at $x$ and imposing periodic boundary conditions. Extend $u_N=(H_N-E)^{-1}\delta_x$ by zero. The fractional-moment bound gives
$\sup_{N\ge N_0}\E\|u_N\|_2^s\le\sup_{N\ge N_0}\sum_y\E|u_N(y)|^s<\infty$.
By Fatou and Fubini, almost surely for Lebesgue-a.e.\ $E$ we have $\liminf_N\|u_N\|_2<\infty$. Hence a subsequence converges weakly in $\ell^2$ to some $u$. Passing to the limit at each site gives $(H-E)u=\delta_x$ since $Vu=\delta_x+Eu-\Delta u\in\ell^2$. Thus the spectral measure $\mu_x$ of $\delta_x$ satisfies $\int|\lambda-E|^{-2}\,d\mu_x(\lambda)\le\|u\|_2^2$ by the spectral theorem. The Simon--Wolff criterion \cite{SW} and the absolute continuity of the single-site law give pure point spectral measure almost surely at each $x$, proving Theorem~A.

\part{Proof of Theorem B}\label{part2}

\section{Halving the absorption at one site}\label{strategy}
The annulus comparison requires $\log M\gtrsim {\bar g}^{-2}$ to control the determinant. The test squares then occupy a fraction of order $M^{-4}$ of the torus. We avoid this loss by estimating the fluctuations of the drift under successive halvings of the absorption at individual sites.

For a vector-valued multiplier $F$ put $B=F-U^*FU$ componentwise. Then
\[
 B_{jj}=b_j(F),\qquad \sum_{j,k}|B_{jk}|^2=\|[F,U]\|_{\HS}^2=2Q_m(F).
\]
The expected loss at a site is proportional to the squared diagonal entry there, with a weight computed in \eqref{energy}. The off-diagonal entries occur in the variation of the diagonal. To identify the weights needed to recover the energy, write $U=I+2\ii A$. Since $[F,U]=-UB$, for $i\ne k$,
\[
 2\ii(F_i-F_k)A_{ik}=-B_{ik}-2\ii\sum_j A_{ij}B_{jk}.
\]
The two terms on the right involve one edge and two edges sharing a vertex. Successive variations of the drift control these terms when a transition density is large. To deal with smaller densities we shall insert one more vertex, using the entropy estimate of Section~\ref{entrsec}. This is the only place where we need paths of three edges.

Section~\ref{restart} states the reduction and prepares the initial grid. Section~\ref{prep} describes the choice of sites. Section~\ref{probe} proves the path estimates and their time-averaged consequences. Sections~\ref{entrsec} and~\ref{conclude} complete the reduction.

\subsection{The one-site transfer}
For a positive absorption field $m$ abbreviate $G=G_m$ and write
\[
 A=\sqrt m G\sqrt m,\quad U=I+2\ii A,\quad
 p_{jk}=|A_{jk}|^2,\quad d_j=\Im A_{jj}=\sum_k p_{jk}.
\]
Here the two-index $p_{jk}$ are scattering weights. We have $A^*A=AA^*=\Im A$, a real symmetric matrix, $0<d_j\le1$ and $\|A\|\le1$.

\smallskip\noindent\emph{The circle law.}
Write $\E_i$ for expectation under the one-site transfer halving $m(i)$, conditional on the present state. In the language of Section~\ref{update} this removes a single part $a$ of strength $m(i)/2$ at $i$. Write $\widetilde U$ for the enlarged scattering matrix on the split parts. Put $v=Ae_i$, $\Xi=I+(2^{-1/2}-1)e_ie_i^\top$. Then $\widetilde U_{aa}=1+\ii A_{ii}$, the column of $\widetilde U$ from $a$ to the retained parts is $\sqrt2\,\ii \Xi v$, and \eqref{phase} reads
\begin{equation}\label{aup}
 A'=\Xi(A-\beta vv^\top)\Xi,\qquad
 \beta=-\ii(Z_{aa}-\widetilde U_{aa})^{-1}=(z-\mathfrak a_i)^{-1},
\end{equation}
with $z=\ii Z_{aa}$ uniform on the unit circle and $\mathfrak a_i=\ii \widetilde U_{aa}=\ii-A_{ii}$. Here $\ii=\sqrt{-1}$ distinguishes the imaginary unit from the site index. Put $\ell_i=2d_i-|A_{ii}|^2\in[d_i,2d_i]$, so that $1-|\mathfrak a_i|^2=\ell_i$ is the quantity $t$ in the proof of Lemma~\ref{mono}. Expanding in negative powers of $z$ gives
\begin{equation}\label{beta}
 \E_i\beta=\E_i\beta^2=0,\quad \E_i|\beta|^2=1/\ell_i,\quad
 |\beta|\le 2/d_i,\quad \E_i|\beta|^4\le 4/d_i^3 .
\end{equation}
\smallskip\noindent\emph{The exact loss.}
For a real symmetric array $h$ with zero diagonal write $P(h)=\sum_{j,k}p_{jk}h_{jk}$. Set $n_j=\Xi_{jj}^2p_{ij}$, so $\sum_j n_j=\ell_i/2$. By \eqref{aup}--\eqref{beta}, $\E_ip'_{jk}=\Xi_{jj}^2\Xi_{kk}^2p_{jk}+n_jn_k/\ell_i$, hence
\begin{equation}\label{expected}
 \E_i[P'(h)-P(h)]
 =-\sum_jp_{ij}h_{ij}+\ell_i^{-1}\sum_{j,k}n_j n_k h_{jk}.
\end{equation}
Also $\E_i d'_j=\Xi_{jj}^2d_j$ by \eqref{aup}. For $h_{jk}=|\chi_j-\chi_k|^2$, $Q_m(\chi)=2P(h)$. The weights from $a$ to the retained parts are $2n_j$, so \eqref{singleloss} gives
\begin{equation}\label{energy}
 Q_m(\chi)-\E_i Q_{m'}(\chi)=\frac{4}{\ell_i}\left|\sum_jp_{ij}(\chi_j-\chi_i)\right|^2.
\end{equation}
Thus $Q_m(\chi)$ for fixed $\chi$ is a supermartingale under any sequence of halvings chosen using the information already revealed. The loss at $i$ is $|b_i(\chi)|^2/(4\ell_i)$.

\subsection{Two auxiliary one-site estimates}
The two quantities we need are the variance of the energy increment and the growth of the third moment of the displacement.

\begin{lemma}\label{localvar}
For a halving and $h_{jk}=|\chi_j-\chi_k|^2$ one has
\[
 \E_i|Q_{m'}(\chi)-Q_m(\chi)|^2\le C d_i\left(d_i^{-1}\sum_jp_{ij}|\chi_j-\chi_i|^2\right)^2 .
\]
For $h_{jk}=|\chi_j-\chi_k|^3$,
\[
 \E_i[P'(h)-P(h)]\le C d_i\left(d_i^{-1}\sum_jp_{ij}|\chi_j-\chi_i|^2\right)^{3/2}.
\]
\end{lemma}
\begin{proof}
Translate so $\chi_i=0$, and put $L=\sum_j p_{ij}|\chi_j|^2$. By unitarity the energy is $\sum_j|\chi_j|^2-\sum_{j,k}|U_{jk}|^2\chi_j\cdot\chi_k$. Only $j,k\ne i$ matter in the second sum, and there $U'_{jk}=U_{jk}-2\ii\beta v_jv_k$ by \eqref{aup}. Hence
\[
 |Q_{m'}(\chi)-Q_m(\chi)|\le 4|\beta|L+4|\beta|^2d_iL.
\]
Indeed, the linear coefficient is bounded using $\|U\|=1$ on the vectors $(v_j\chi_j)$, and $|\sum_jp_{ij}\chi_j|^2\le d_iL$. Now \eqref{beta} gives the required second moment $CL^2/d_i$.

 For the cube, the pure terms cancel in \eqref{expected}. Use
$|u-v|^3\le |u|^3+|v|^3+3|u|^2|v|+3|u||v|^2$
and $\sum_j n_j |\chi_j|\le(d_i L)^{1/2}$. The remaining terms are bounded by $CL(d_iL)^{1/2}/\ell_i$, as required.
\end{proof}

\subsection{A sharper starting estimate}
Fourier averaging saves one power of $1/{\bar g}$ in \eqref{rough}.

\begin{lemma}\label{profiles}
For a constant $u>0$, $u\le g$, a field $0\le m\le u$, and a deterministic $\chi$,
\begin{equation}\label{profile}
 \E Q_m(\chi)\le\E Q_u(\chi)\le C\sigma(u)\sum_{x\sim y}|\chi(x)-\chi(y)|^2.
\end{equation}
There exists an absolute $C_0\ge1$ such that for all sufficiently large $N$,
\begin{equation}\label{initial}
 \sigma(\bar g)+\Im G_g(0,0)\le P_0,\qquad
 P_0=C_0\big(1+d(E)/\bar g\big).
\end{equation}
\end{lemma}
\begin{proof}
For each displacement $z$, telescope $\chi(x+z)-\chi(x)$ along a shortest lattice path and sum the squared differences over $x$. Cauchy--Schwarz gives a bound by $|z|_1^2\sum_{x\sim y}|\chi(x)-\chi(y)|^2$. Now $|z|_1^2\le C|f(x+z)-f(x)|^2$ and $\E P_u(x,x+z)$ is independent of $x$. This proves \eqref{profile} by Lemma~\ref{mono}.

If $g>1$ use \eqref{rough} at $\bar g=1$ and $\Im G_g(0,0)\le 1/g$. Otherwise $G_{\bar g}$ is deterministic. In the Fourier basis its multiplier is $\rho(k)=(e(k)-E-\ii {\bar g})^{-1}$ with $e(k)=2\cos k_1+2\cos k_2$. Write $a=2\pi/N$. The two components of each $f_j$ combine into multiplication by $e^{\ii a x_j}/a$, a shift divided by $a$ in Fourier space. Thus
\[
 \sigma({\bar g})=\frac{2{\bar g}^2}{N^2}\sum_{k,j}\left|\frac{\rho(k+a e_j)-\rho(k)}a\right|^2
 \longrightarrow 2{\bar g}^2\int_{[-\pi,\pi]^2}
   \frac{|\nabla e(k)|^2}{((e(k)-E)^2+{\bar g}^2)^2}\frac{dk}{(2\pi)^2}.
\]
Here $k$ ranges over the Fourier mesh and $e_j$ are the unit coordinate vectors. The equality follows from $Q_{\bar g}(f)=2{\bar g}^2\|[f,G_{\bar g}]\|_{\HS}^2$, and convergence is uniform in $E$ since the first two derivatives of $\rho$ are uniformly bounded for fixed ${\bar g}$.
By symmetry of the limiting integral we may take $E\ge0$. Write $d\kappa=dk/(2\pi)^2$. For $w(t)=((t-E)^2+\bar g^2)^{-2}$, integration by parts using $\Delta_k e=-e$ gives
\[
 \int |\nabla e|^2w(e)\,d\kappa
 =\int_\R w(t)\int_{\{e\ge t\}} e\,d\kappa\,dt
 \le C\int_\R w(t)(4-t)_+\,dt .
\]
Indeed use the primitive $\int_{-\infty}^u w(t)\,dt$ and $4-e(k)\ge c|k|^2$. Since $(4-t)_+\le d(E)+|E-t|$, multiplication by $2\bar g^2$ gives $C(1+d(E)/\bar g)$.

For $|E|\le3$ the bound $1/\bar g$ suffices for $\Im G_{\bar g}(0,0)$. For $E\ge3$ the limiting integral of $\bar g/((e-E)^2+\bar g^2)$ is bounded uniformly. On $e\le2$ this is immediate. On $e>2$ set $u_j=2\sin(k_j/2)$, so $e=4-|u|^2$ and the inverse Jacobian is bounded. Polar coordinates reduce the integral to a constant times the integral of the Cauchy kernel. Use symmetry for $E\le-3$. The Riemann sums again converge uniformly in $E$ for fixed $\bar g$, proving \eqref{initial}.
\end{proof}

We will use the following consequence repeatedly. Suppose $\chi$ is supported in a square of side $Ch$, is bounded by $C$ and has Lipschitz constant $C/h$, with $1\le h\le N/10$. Then
\begin{equation}\label{profileinit}
 Q_{\bar g}(\chi)\le CP_0.
\end{equation}
Indeed its lattice Dirichlet energy is bounded. For $g\le1$ the initial matrix is deterministic, and for $g>1$ the commutator bound in \eqref{rough} holds pointwise at absorption one.

\section{Restarting on a coarser grid}\label{restart}

Put $V=N^2$ and write
\[
 \rho_{ij}=|f_i-f_j|,\quad e_i=2\sum_j p_{ij}\rho_{ij}^2,\quad
 q_i=\frac{e_i}{2d_i},\qquad T_3=\sum_{i,j}p_{ij}\rho_{ij}^3 .
\]
Thus $\sum_i e_i=Q_m(f)$ and $q_i$ is the mean square jump under $p_{ij}/d_i$. Recall that $\sigma(m)=V^{-1}\E Q_m(f)$ also for a nonconstant deterministic field.

Our goal is to reduce a bound $Y$ on $\sigma$ by a fixed factor in at most $C_\delta Y$ logarithmic scales. At the start of the next run we need the smaller bound on the energy in large boxes. At constant absorption $\mu$, the cutoff in Lemma~\ref{locality} has to be taken larger than $\mu^{-1}$ to make its error small. Instead we retain the original absorption on strips surrounding cells of side $b$, which can be much smaller than $\mu^{-1}$. Only a sparse subset of the strips will survive the next run.

\subsection{The fields at the ends of a run}
Write $\tau=\log(e/\bar g)$. Take $K\ge P_0+\tau$ to be a sufficiently large power of $8$ and put $w=\lceil K^6/\bar g\rceil$. We use powers of $K$ to separate the scales. Their precise exponents will play no role in the length bound. For a power $b$ of $8$ dividing $N$ with
\[
 w K^{40}\le b\le\exp(K^3),\qquad N\ge100 b ,
\]
partition the torus into cells $J$ given by translates of $\{0,\ldots,b-1\}^2$ by vectors in $b\Z^2$. Let $\mathcal S_b$ consist of the sites at distance at most $w$ from the grid lines. Let $\nu_b$ be the largest number $\bar g 2^{-k}$, $k\ge0$ integral, at most $b^{-2}$. Set
\[
 m_b=\begin{cases}
 \bar g &\text{on }\mathcal S_b,\\
 \nu_b&\text{elsewhere},
 \end{cases}
 \qquad \tfrac12 b^{-2}<\nu_b\le b^{-2}.
\]
As illustrated in Figure~\ref{fig:grid}, if $b$ divides $b_+$ then $\mathcal S_{b_+}\subset\mathcal S_b$ and $m_{b_+}\le m_b$. In particular the passage to the coarser grid requires only halvings.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.62cm,y=.62cm,font=\small]
\begin{scope}
\fill[inner!20] (2,2) rectangle (3,3);
\foreach \j in {0,...,5}{
 \draw[ring!85!black,line width=1.6pt] (\j,0)--(\j,5) (0,\j)--(5,\j);
}
\draw[navy,dashed,very thick] (1,1) rectangle (4,4);
\node at (2.5,2.5) {$J$};
\node[fill=white,inner sep=1pt,text=navy] at (2.5,3.5) {$J^+$};
\node at (2.5,-.65) {Local restriction};
\end{scope}
\draw[->,navy,thick] (5.8,2.5)--(9.4,2.5) node[midway,above] {reveal};
\begin{scope}[xshift=6.4cm]
\foreach \j in {0,...,6}{
 \draw[black!32,densely dashed] ({5*\j/6},0)--({5*\j/6},5) (0,{5*\j/6})--(5,{5*\j/6});
}
\foreach \j in {0,2.5,5}{
 \draw[ring!85!black,line width=1.6pt] (\j,0)--(\j,5) (0,\j)--(5,\j);
}
\node at (2.5,-.65) {Retained strips};
\draw[<->,navy] (0,5.35)--(2.5,5.35)node[midway,above] {$b_+$};
\end{scope}
\draw[<->,navy] (0,5.35)--(1,5.35)node[midway,above] {$b$};
\end{tikzpicture}
\caption{The boundary of the nine-cell restriction $J^+$ lies in absorbing strips. At the next run only the solid grid on the right stays at absorption $\bar g$. The dashed grid lines there are released. The scales are schematic.}\label{fig:grid}
\end{figure}

\begin{proposition}[One reduction]\label{oneagain}
Fix $0<\delta<1/2$. There is a constant $A_\delta$ such that, for $1\le Y\le P_0$, setting
\begin{equation}\label{scaleratio}
 n=\lceil A_\delta Y\rceil,\qquad r_0=K^8 b,\qquad
 b_+=K^{40}r_0\, 8^n ,
\end{equation}
we have
\[
 \sigma(m_b)\le Y\quad\Longrightarrow\quad \sigma(m_{b_+})\le\delta Y .
\]
Here $K,b$ are powers of $8$, $K$ is sufficiently large depending only on $\delta$, both grids satisfy the size conditions above, and $N$ is sufficiently large for \eqref{initial}.
\end{proposition}

We first establish the estimates needed at the initial grid. The proof of the proposition occupies Sections~\ref{prep}--\ref{conclude}.

\subsection{Locality at the cell scale}
For a cell $J$ let $J^+$ be its union with its eight neighbours. For $x\in J$ compute $\widehat e_x$ as $e_x$ with the resolvent restricted to $J^+$ and the sum over $y\in J^+$. At $m_b$,
\begin{equation}\label{gridlocal}
 |e_x-\widehat e_x|\le K^{-10},\qquad
 \sum_{y\notin J^+}p_{xy}\rho_{xy}^3\le K^{-10}.
\end{equation}
Indeed, put $\mu=\nu_b$ and use \eqref{row} with the weight
\[
 \lambda(y)=\frac{\mu}{32}\dist(x,y)+
 \frac{\bar g}{32}\min\{w/2,(\dist(y,J)-b+w/2)_+\}.
\]
The second term changes only in the outermost $w/2+1$ layers of $J^+$, so both endpoints of each such edge belong to $\mathcal S_b$. At exterior sites it equals $\bar g w/64$. Hence the cubic tail is at most $C\mu^{-3}\exp(-c K^6)$, which also controls the quadratic tail up to a constant. On $J^+$ the resolvent identity across the cut bounds the difference of the two rows in $\ell^2$ by $4\mu^{-1}$ times the norm of the full row outside $J^+$. By \eqref{row} this last norm is at most $C\mu^{-1}\exp(-c K^6)$. Both rows have norm at most $\mu^{-1}$ and $\rho_{xy}\le Cb$ inside. The error in the interior sum is therefore at most $Cb^2\mu^{-3}\exp(-c K^6)$. Since $\mu^{-1}<2b^2$ and $\log b\le K^3$, these estimates imply \eqref{gridlocal}. In particular, if $\sigma(m_b)\le Y$, then
\begin{equation}\label{startthird}
 \E T_3\le C V bY .
\end{equation}

\subsection{The mass budget for adaptive halvings}
Reveal preassigned independent Cauchy increments only after choosing the site. Each selected increment is fresh, and completion has the prescribed law.

For a shrinking active set $S$, $\E_i\sum_{j\in S'}d'_j\le\sum_{j\in S}d_j-d_i/2$ by $\E_i d'_j=\Xi_{jj}^2 d_j$. Thus the expected accumulated $d_i$ is at most twice the entering expected active mass. Suppose $\E Q_m(f)\le VY$ throughout, $Y\ge1$. At stages $s=1,8,\ldots$, halve at active sites with $q_i<s^2$ until none remain. Since $Q_m(f)=2\sum_i d_iq_i$, the expected active mass at the end of stage $s$ is at most $VY/(2s^2)$. Consequently
\begin{equation}\label{massbudget}
 \E\sum_{\text{halvings at stage }s}d_i\le CVY/s^2 ,
\end{equation}
including the first stage since $d_i\le1$. After stage $s$ any further halvings have expected total mass cost at most $VY/s^2$.

\subsection{A second moment for a cell}
Put $Z_J=b^{-2}\sum_{x\in J} e_x$. Periodicity gives $\E Z_J=\sigma(m_b)$. We claim
\begin{equation}\label{localsecond}
 \E Z_J^2\le CP_0^2\le CK^2.
\end{equation}
Choose the lower left corner $o_J$ of each cell and take
$\chi_J(x)=(1-\dist(x,J^+)/b)_+(f_x-f_{o_J})/b$.
By \eqref{gridlocal}, $Z_J\le Q_{m_b}(\chi_J)+CK^{-10}$. The profiles satisfy \eqref{profileinit} and have bounded overlap.

Start at $\bar g$, freezing $\mathcal S_b$ and sites reaching $\nu_b$. Use stages $s=1,8,\ldots,b$ as above, then complete the remaining halvings. The final field has the law at $m_b$. Set $\Phi(u)=(u-C_1P_0)_+^2$ with $C_1$ large enough that all the initial values $\Phi(Q_{\bar g}(\chi_J))$ vanish. Since $\Phi'\ge0$ and
$\Phi(u+v)\le\Phi(u)+\Phi'(u)v+v^2$, the conditional increase in the sum of these observables at a halving at $i$ is bounded by
\begin{equation}\label{profilecost}
 C d_i\min(q_i/b^2,1)^2 .
\end{equation}
Indeed use \eqref{energy} and Lemma~\ref{localvar}, then bound the sum of squares by the square of the sum, using
$\sum_J|\chi_J(i)-\chi_J(j)|^2\le C\min(\rho_{ij}^2/b^2,1)$.
The same estimate holds with $b$ replaced by $h$ for any bounded-overlap family at scale $h$, and with any common threshold in $\Phi$.

By monotonicity $\E Q_m(f)\le VP_0$. At stage $s\le b$, \eqref{massbudget} bounds the expected total increase by $CVP_0 s^{-2}(s/b)^4$; the remaining halvings cost at most $CVP_0/b^2$. Summing the geometric series and dividing by the number $V/b^2$ of cells gives $\E\Phi(Q_{m_b}(\chi_J))\le CP_0$ by grid translation symmetry of the final field. This proves \eqref{localsecond}.

\subsection{Spatial averaging}
Suppose $\sigma(m_b)\le Y$ and $\chi$ satisfies the profile hypotheses of \eqref{profileinit} at scale $h\ge r_0$. For a sufficiently large absolute $C_2$,
\begin{equation}\label{spread}
 \E\big(Q_{m_b}(\chi)-C_2 Y\big)_+^2\le CK^2(b/h)^2 .
\end{equation}
By symmetry and the Lipschitz bound,
$Q_{m_b}(\chi)\le Ch^{-2}\sum_{x\in\operatorname{supp}\chi}e_x$.
Cover the support by the $O((h/b)^2)$ cells meeting it. Replace $Z_J$ by $\widehat Z_J=b^{-2}\sum_{x\in J}\widehat e_x$ with error at most $K^{-10}$. These variables have means at most $Y+K^{-10}$ and second moments at most $CK^2$. Each is independent of all but a bounded number of others since their defining restrictions are disjoint for distant cells. Thus the upper bound
\[
 Z=C(b/h)^2\sum_{J\text{ meeting the support}}(\widehat Z_J+K^{-10})
\]
has mean at most $C_2Y$ and variance at most $CK^2(b/h)^2$ by Cauchy--Schwarz on the remaining covariances. Now $(Q_{m_b}(\chi)-C_2Y)_+\le |Z-\E Z|$.

\section{Adaptive reduction of the absorption}\label{prep}
Assume the hypotheses of Proposition~\ref{oneagain} and start at $m_b$. We abbreviate $Q_m$ by $Q$ at the current field. We freeze the retained strips $\mathcal S_{b_+}$ and every site that reaches the floor $\nu=\nu_{b_+}$. Let $S$ denote the remaining sites, a set which can only shrink.

\subsection{Preparation and two rates}
At the successive scales $s'=1,8,\ldots,r_0$, including $r_0$, halve at sites of $S$ with $q_i<(s')^2$ until none remain. Recompute the state after every halving and break ties by site order. We then run the clocks for time $T$, letting the scale grow continuously,
\[
 T=8n\log 8,\qquad r=r(t)=r_0e^{t/8},\qquad 0\le t\le T .
\]
On $S$ halve at rate $\lambda_i=1$ when $q_i<r^2$, and at a small absolute rate $\lambda_i=\lambda_*>0$ otherwise. Use independent rate-one Poisson clocks, accepting a ring with the indicated probability computed just before it. The slow rate controls the growth of the third moment. Its positive lower bound lets us estimate the variation at every unfrozen site. After time $T$ finish all outstanding halvings to $m_{b_+}$. Figure~\ref{fig:stage} illustrates a run.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[inner!6] (0,-.32) rectangle (4.45,2.05);
\fill[ring!9] (4.45,-.32) rectangle (11.7,2.05);
\node[inner] at (2.225,2.43) {Preparation through $r_0$};
\node[ring!55!black] at (8.075,2.43) {Two rates, increasing scale};
\foreach \row/\site in {1.65/1,.85/2,.05/3}{
 \node[anchor=east] at (-.13,\row) {$i_{\site}$};
 \draw[navy!40] (.07,\row)--(11.63,\row);
}
\draw[navy!65,densely dashed] (4.45,2.05)--(4.45,-.44);
\foreach \xx/\row/\event in {.60/1.65/1,1.89/.05/2,3.18/1.65/3}{
 \filldraw[inner] (\xx,\row) circle(2.8pt);
 \node[below,inner,font=\footnotesize] at (\xx,-.4) {step \event};
}
\foreach \xx/\row in {5.14/.85,6.02/1.65,8.44/.85,9.88/.05,10.99/.85}
 \fill[ring!70!black] (\xx,\row) circle(2.8pt);
\draw[ring!60!black,thick] (7.25,.85) circle(2.8pt);
\draw[navy,thick] (6.02,1.65) circle(5pt);
\draw[navy,densely dashed,thick] (6.21,1.65)--(11.63,1.65);
\node[above,navy,font=\footnotesize] at (7.42,1.65) {frozen at $\nu$};
\foreach \xx in {9.03,10.51}{
 \draw[navy,thick] (\xx-.085,1.565)--(\xx+.085,1.735) (\xx-.085,1.735)--(\xx+.085,1.565);
}
\draw[->,navy] (4.45,-.4)--(11.85,-.4);
\foreach \xx/\tt in {4.45/0,8.075/{T/2},11.7/T}{
 \draw[navy] (\xx,-.34)--(\xx,-.46);
 \node[below,font=\footnotesize] at (\xx,-.45) {$t=\tt$};
}
\end{tikzpicture}
\caption{One run on three sites outside the retained strips. Solid dots indicate halvings. The open dot is a rejected ring at a slow site. The circled halving takes $i_1$ to the floor, so its subsequent rings (crosses) have no effect.}\label{fig:stage}
\end{figure}

There are at most $4V\log_2 b_+$ halvings. By the preassigned increments and \eqref{energy}, we can finish at any stopping point with the prescribed final law. In particular, throughout the run
\begin{equation}\label{sandwich}
 \sigma(m_{b_+})\le V^{-1}\E Q_m(f)\le Y.
\end{equation}
Also $G$ is a bounded martingale by \eqref{lloyd}, so
\begin{equation}\label{floor}
 \E\sum_{i:m(i)=\nu}d_i\le\nu\E\sum_i\Im G(i,i)=V\nu\Im G_g(0,0)\le VP_0/b_+^2.
\end{equation}

In particular we never need the law of the potential conditional on a randomly selected field. For a bounded function $H$ of the state, with no explicit time dependence,
\[
 \LL H=\sum_{i\in S}\lambda_i\E_i(H'-H),\qquad
 \E H(t)-\E H(0)=\int_0^t \E\LL H(u)\,du .
\]
This is the compensated Poisson clock identity, with the acceptance probabilities and the revealed Cauchy increments conditioned on the past.

\subsection{Mass and jump lengths}
By \eqref{massbudget} the expected sum of $d_i$ at preparation stage $s'$ is at most $CVY/(s')^2$. Each halving increases the conditional mean of $T_3$ by at most $Cd_i(s')^3$ by Lemma~\ref{localvar}. Summing the resulting $CVYs'$ geometrically and using \eqref{startthird} gives $\E T_3\le CVY r_0$ at the end of preparation.

 At clock time zero $\E\sum_S d_i\le VY/(2r_0^2)$. For $M(t)=\E\sum_S d_i$ one has
\[
 M'\le-M/2+CVY/r^2,\qquad
 (\E T_3)'\le CVYr+C\lambda_*\E T_3.
\]
Indeed slow sites have mass at most $Q(f)/(2r^2)$, fast sites use $q_i^{3/2}\le rq_i$, and $\sum d_i q_i^{3/2}\le T_3$ by Jensen. Take $C\lambda_*<1/16$. Since $(r^2)^\prime=r^2/4$ and $(1/r)^\prime=-1/(8r)$, both $r^2 M$ and $\E T_3/r$ satisfy $u^\prime\le-cu+CVY$. Thus
\begin{equation}\label{clock}
 M(t)\le CVY/r^2,\qquad \E T_3\le CVYr .
\end{equation}

\section{What a small loss implies}\label{probe}
\subsection{Paths of at most three edges}
For a fixed real profile $F$ put
\[
 B=F-U^*FU,\quad b_j=B_{jj},\quad W=\sum_{jk}|B_{jk}|^2,
 \qquad J=\sum_j |b_j|^2/d_j .
\]
The statements add over components of a vector $F$. Since $B=-U^*[F,U]$ and $B$ is Hermitian,
\begin{equation}\label{driftrow}
 b_j=4\sum_k p_{jk}(F_j-F_k),\qquad
 \sum_k|B_{jk}|^2=4\sum_k p_{jk}|F_j-F_k|^2 .
\end{equation}
Define $W_{\rm fr}=\sum_{j\notin S,k}|B_{jk}|^2$.
Write $\int \psi(x)\,d\varpi(x)=\sum_{x\in S}d_x\psi(x)$ and set
\[
 z_{xy}=\frac{A_{xy}}{\sqrt{d_xd_y}},\quad u_{xy}=|z_{xy}|^2,\quad
 w_{xy}=\frac{u_{xy}}{1+u_{xy}},\quad \mathcal B_{xy}=\frac{B_{xy}}{\sqrt{d_xd_y}}.
\]
For $h=0,1,2,3$ let
\[
 H_h=\int |\mathcal B_{x_0x_h}|^2\prod_{v=1}^h w_{x_{v-1}x_v}\prod_{v=0}^h d\varpi(x_v).
\]
All repetitions are allowed. Thus $H_0=\sum_{S}|b_j|^2/d_j$. By Cauchy--Schwarz in \eqref{driftrow},
$J\le4W$ and $J-H_0\le4W_{\rm fr}$. Also $\int w_{xy}\,d\varpi(y)\le\int u_{xy}\,d\varpi(y)\le1$,
so $H_h\le W$ for $h\ge1$ by bounding the last edge by one and summing the internal vertices backwards.

For $h\ge1$ the two endpoint masses cancel the denominator in $|\mathcal B_{x_0x_h}|^2$. Thus each path contributes $|B_{x_0x_h}|^2$ times one factor $w$ per edge and one mass $d$ per internal vertex. In particular
\[
 H_1=\sum_{j,k\in S}w_{jk}|B_{jk}|^2,\qquad
 H_2=\sum_{j,i,k\in S}d_i w_{ji}w_{ik}|B_{jk}|^2 .
\]
The passage from $H_h$ to $H_{h+1}$ amounts to inserting a vertex into an edge, as in Figure~\ref{fig:insert}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,pt/.style={circle,fill=navy,inner sep=2.1pt},old/.style={navy,thick},add/.style={ring!75!black,very thick}]
\foreach \x/\q/\lab in {0/1/{$w_{jk}$},4.7/2/{$d_i w_{ji}w_{ik}$},9.4/3/{$d_i d_l w_{ji}w_{il}w_{lk}$}}{
 \begin{scope}[xshift=\x cm]
 \node[navy] at (1.5,1.72) {$H_{\q}$};
 \ifnum\q=1
 \draw[old] (0,0)--(3,0);
 \else
 \ifnum\q=2
 \draw[navy!45,dashed] (0,0)--(3,0);
 \draw[add] (0,0)--(1.5,1)--(3,0);
 \node[pt,fill=ring!75!black,label=above:$i$] at (1.5,1) {};
 \else
 \draw[old] (0,0)--(.9,1);
 \draw[navy!45,dashed] (.9,1)--(3,0);
 \draw[add] (.9,1)--(2.1,1)--(3,0);
 \node[pt,label=above:$i$] at (.9,1) {};
 \node[pt,fill=ring!75!black,label=above:$l$] at (2.1,1) {};
 \fi\fi
 \node[pt,label=below:$j$] at (0,0) {};
 \node[pt,label=below:$k$] at (3,0) {};
 \node at (1.5,-.73) {\lab};
 \end{scope}
}
\foreach \x in {3.4,8.1} \draw[->,inner,thick] (\x,.35)--++(.87,0);
\end{tikzpicture}
\caption{The endpoints $j,k$ stay fixed. Each insertion replaces a dashed edge by two green edges. The weights below the paths multiply the same $|B_{jk}|^2$.}\label{fig:insert}
\end{figure}

\begin{lemma}\label{pathlemma}
For the generator of Section~\ref{prep}, with any rates in $[\lambda_*,1]$, there are constants $c,C>0$ depending only on $\lambda_*$ such that
\begin{align}
 -\LL W&\ge c H_0, & \LL J&\ge cH_1-CJ,\label{first}\\
 \LL H_h&\ge cH_{h+1}-C\sum_{v=0}^h H_v &&(h=1,2).\label{higher}
\end{align}
\end{lemma}
The first inequality follows from \eqref{energy}, since $W=2Q_m(F)$. In the variation of $b_j$ at $i$ the linear term contains $B_{ji}A_{ij}$. Its square gives the gain in $H_1$. Subsequently a variation of an edge $jk$ inserts the path $j,i,k$.

\smallskip
The proof occupies the next three subsections. The time-averaged consequence used in the rest of the argument is \eqref{avg}.

\subsection{From the diagonal to one edge}
We prove Lemma~\ref{pathlemma} at a fixed state and for one component of $F$. The inequalities then add over components. For one halving at $i$ write $d=d_i$, $\ell=\ell_i$, $\mathfrak a_i=\ii-A_{ii}$, $s_j=\Xi_{jj}^2$ and $n_j=s_j p_{ij}$ as in Section~\ref{strategy}. In one-site calculations only, let $t=d\beta=d/(\zeta-\mathfrak a_i)$ with $\zeta$ uniform on the unit circle. By \eqref{aup},
\begin{equation}\label{normalized}
 \alpha_j=z_{ij},\quad a_j=|\alpha_j|^2,\quad
 r_j=\frac{d'_j}{s_jd_j}=1-\Im(t\alpha_j^2),\qquad
 \frac{A'_{jk}}{\sqrt{s_js_kd_jd_k}}=z_{jk}-t\alpha_j\alpha_k .
\end{equation}
These formulas include $j=i$ or $k=i$. In particular $da_j=p_{ij}/d_j\le1$.

Let $v=Ae_i$ and $\Theta=I-\beta e_i v^\top$. By \eqref{aup},
\[
 A'=\Xi A\Theta \Xi,\qquad B'=\Xi\Theta^*B\Theta \Xi .
\]
Indeed subtract $F_i I$ from $F$. Then $F\Theta=F\Xi=F$, so substitution in $B=2\ii(A^*F-FA)-4A^*FA$ proves the identity.
For $j\ne i$, $d'_j=d_j-\Im(\beta v_j^2)$ has mean $d_j$. Put
\[
 \mathfrak r=b'_j-b_j-(b_j/d_j)(d'_j-d_j)
 =-2\Re(\beta B_{ji}v_j)+|\beta|^2p_{ij}b_i+(b_j/d_j)\Im(\beta v_j^2).
\]
Expanding the square around $(b_j/d_j)d'_j$ gives
\[
 \E_i(|b'_j|^2/d'_j)-|b_j|^2/d_j
 =2b_j b_i p_{ij}/(d_j\ell)+\E_i(|\mathfrak r|^2/d'_j).
\]
The leading term of $\mathfrak r$ has, by \eqref{beta}, second moment $2p_{ij}|B_{ji}|^2/\ell$.
Use $d'_j\le \widehat d_j=d_j+2p_{ij}/d$ and $|a+b|^2\ge |a|^2/2-|b|^2$ to bound the last expectation below by
\[
 \frac{p_{ij}|B_{ji}|^2}{\ell \widehat d_j}
 -\frac{C p_{ij}^2}{\widehat d_j}\left(\frac{|b_i|^2}{d^3}+\frac{|b_j|^2}{d d_j^2}\right).
\]
The first coefficient is at least $w_{ij}/4$. Using $p_{ij}/\widehat d_j\le d/2$ and summing rows or columns bounds the errors by $CJ$. The mixed term costs at most $2J$ by $2|ab|\le a^2+b^2$ applied to $b_i/d,b_j/d_j$ with weight $p_{ij}$. Updated sites lose at most $J$ in total, and the missing diagonal in $H_1$ costs at most $J$. Keeping $\lambda_*$ on gains and using one on losses proves \eqref{first}.

\subsection{A common truncation for one or two edges}
Fix a path $j=x_0,\ldots,x_h=k$, $h=1,2$, and $i$ outside its vertices. Put $\Gamma_1=\sum_m a_{x_m}$, $\Gamma=1+\Gamma_1$, $\omega=\Gamma t$, $\mathfrak b=\mathcal B_{jk}$. Expand the product of edge amplitudes
\[
 \prod_{e=xy}\frac{z_{xy}-t\alpha_x\alpha_y}{\sqrt{1+|z_{xy}|^2}}
 =Z+\omega V+\omega^2 Q,\qquad V=\sum_e V_e,\quad v=\sum_e|V_e|.
\]
Here $V_e$ takes the linear term from edge $e$ and $Q=0$ for one edge. Write $P=|Z|^2=\prod_e w_e$. By \eqref{normalized} and the formula for $B'$, the new integrand against the old measures is $M|(Z+\omega V+\omega^2 Q)(\mathfrak b+\Upsilon)|^2$, where
\begin{align*}
 M&=\prod_{m=1}^{h-1}r_{x_m}\prod_{e=xy}\frac{1+|z_{xy}|^2}{r_xr_y+|z_{xy}-t\alpha_x\alpha_y|^2},\\
 \Upsilon&=-t\alpha_k\mathcal B_{ji}-\bar t\bar\alpha_j\mathcal B_{ik}+|t|^2\bar\alpha_j\alpha_k\mathcal B_{ii},\\
 L&=\sqrt{a_k}|\mathcal B_{ji}|+\sqrt{a_j}|\mathcal B_{ik}|+\Gamma^{-1}\sqrt{a_ja_k}|\mathcal B_{ii}|.
\end{align*}
Thus $|\Upsilon|\le32|t|L$ on $\Omega=\{|\omega|\le32\}$.

\paragraph*{\textbf{The circle integral.}} For $p>1$ we have
\begin{equation}\label{trunc}
 \PP_i(\Omega^c)\le Cd\Gamma_1,\quad
 |\E_i t\id_\Omega|\le Cd\id_{\Gamma>16},\qquad
 \E_i |t|^p\id_\Omega\le C_p d\Gamma ^{1-p}.
\end{equation}
The part of the unit circle within distance $s$ of any point has measure $O(s)$, so $\PP_i(|t|>s)\le Cd/s$ gives the moment bound. If $\Gamma\le16$ there is no truncation; otherwise $\Gamma\le2\Gamma_1$. With $\kappa=\mathfrak a_i$, the identity $|\kappa t+d|=|t|$ gives $2d\Re(\kappa t)=\ell|t|^2-d^2$, hence $\E_i|\Re(\kappa t)|\le d$. Also $\E_i\Im(\kappa t)\id_\Omega=0$ by reflection. Divide by $|\kappa|$ if $|\kappa|\ge1/2$, or use $|t|\le2d$ otherwise.

There is a subset of $\Omega$ of probability $\ge cd\Gamma$ on which $\Gamma|t|\ge c$ and $M\ge c$. Recall $d\Gamma\le4$ and rotate $\mathfrak a_i$ to $a=|\mathfrak a_i|$. If $d\Gamma\le1/100$, take $16d\Gamma\le\theta\le32d\Gamma$: there $c\le\Gamma|t|\le1/2$, so every $r_x\ge1/2$. Otherwise $d\Gamma\asymp1$. If $a\ge1/2$, take $\pi/2\le\theta\le\pi$, where $d/2\le |t|\le d/\sqrt{1+a^2}$ and thus $r_x\ge1-1/\sqrt{1+a^2}$. If $a<1/2$, then $2d/3\le|t|\le2d$, and the possible middle vertex has $0\le r_x\le3$ and $\E_i r_x=1$, so $r_x\ge1/2$ on a set of probability at least $1/5$. In all cases the normalised denominators in $M$ are bounded above since $\Gamma|t|\le32$.

\paragraph*{\textbf{Testing against the linear part.}} Write $\langle f\rangle=\E_i[\id_\Omega\min(M,2)f]$. Then
\[
 \langle1\rangle\ge1-Cd\Gamma_1,\qquad |\langle\omega\rangle|\le Cd\Gamma_1,\qquad
 cd\Gamma\le\langle|\omega|^2\rangle\le Cd\Gamma .
\]
Indeed $\min(M,2)=1+\ell_1(t)+O(\Gamma_1^2|t|^2)$ for a real-linear form of norm $O(\Gamma_1)$, by expanding the factors for small $\Gamma_1|t|$ and using boundedness otherwise. Apply \eqref{trunc} and the subset above.

Put $\mathfrak c=(Z+\omega V)\mathfrak b$. The updated square is at least
\[
 |\mathfrak c|^2+2\Re\bar{\mathfrak c}\big[\omega^2 Q\mathfrak b+(Z+\omega V+\omega^2 Q)\Upsilon\big].
\]
Average this lower bound with $\langle\cdot\rangle$ and subtract $P|\mathfrak b|^2$. For the change $\Delta_h$ of the integrand we obtain, for any $\eta>0$,
\begin{align}
 d^{-1}\E_i\Delta_h\ge{}&c\Gamma v^2|\mathfrak b|^2
 -C_\eta(\Gamma_1 P+\Gamma|ZQ|+\Gamma|Q|^2)|\mathfrak b|^2-\eta PL^2/\Gamma\notag\\
 &-C\big[|Z|v|\mathfrak b|L+(v^2+|Q|^2)L^2/\Gamma+P\sqrt{a_ja_k}|\mathfrak b\mathcal B_{ii}|/\Gamma\big].\label{variation}
\end{align}
Indeed $|V|^2\ge v^2-4|ZQ|$ since $|V_1V_2|=|ZQ|$ for two edges. After division by $d$ the linear cross term and the $Q\mathfrak b$ error cost
$C(\Gamma_1|Z|v+\Gamma|ZQ|+\Gamma v|Q|)|\mathfrak b|^2$.
For $P\bar{\mathfrak b}\Upsilon$ use the first moment for the linear terms, costing $CP|\mathfrak b|\Gamma_1 L/\Gamma$, and the second for the diagonal term. The remaining products with $\Upsilon$ cost
$C|\mathfrak b|[|Z|(v+|Q|)+v(v+|Q|)]L$ since $|\omega|\le32$. Apply Young's inequality, pairing $v|\mathfrak b|$ in these products with a small fraction of the gain, except for $|Z|v|\mathfrak b|L$ which we sum directly. Use $\eta PL^2/\Gamma$ for the terms with $\Gamma_1 PL/\Gamma$ and $|ZQ|L$.

\subsection{Summing the variation}
Integrate against the path measures and $d\varpi(i)$, cancelling $d^{-1}$. Write $I_h$ for the integral of $\Gamma v^2|\mathfrak b|^2$ off the path and $S_h=\sum_{m=0}^h H_m$. Updates on the path lose at most $(h+1)H_h$. Extend errors to unrestricted tuples. Each leaf attached by $w$ or $u$ costs at most one, leaving $H_m$ for a chain of length $m$ between the indices of the squared $\mathcal B$ entry. This counts positions even when values coincide.

Thus $P\Gamma_1|\mathfrak b|^2$ costs at most $(h+1)H_h$, and the last term of \eqref{variation} costs $CS_h$ by $2|ab|\le a^2+b^2$ and $2\sqrt{a_ja_k}\le a_j+a_k$. Also $PL^2/\Gamma$ costs $CS_{h+1}$ since $a_j/\Gamma\le w_{ij}$ and similarly at $k$, while $a_ja_k/\Gamma^3\le w_{ij}$. For $h=2$ with path $j,l,k$,
\[
 \Gamma|ZQ|\le\sqrt{P a_l}\sqrt{a_l w_{ij}w_{ik}},\qquad
 \Gamma|Q|^2\le a_l w_{ij}w_{ik}.
\]
Thus the $Q$ terms cost $CS_h$ by Cauchy--Schwarz and summation in $l$, using also $L^2/\Gamma^2\le C(|\mathcal B_{ik}|^2+|\mathcal B_{ji}|^2+|\mathcal B_{ii}|^2)$.

For the $\sqrt{a_j}|\mathcal B_{ik}|$ term orient $e=xy$ towards $k$ and put $P_{-e}=\prod_{f\ne e}w_f$. Since $|V_e|^2=P_{-e}a_xa_y/(\Gamma^2(1+|z_e|^2))$,
\[
 |ZV_e|\sqrt{a_j}\le\sqrt{P a_x}\sqrt{P_{-e}w_{ij}w_{iy}},\qquad
 |V_e|^2a_j/\Gamma\le P_{-e}w_{ix}w_{iy}.
\]
Cauchy--Schwarz in the first bound and direct summation in the second cost $CS_h$. In both, the chain goes from $i$ to $y$ and then to $k$, with the prefix attached at $j$ or $x$. Reverse for the other endpoint. The same bounds apply to the diagonal term of $L$ since $\sqrt{a_k}/\Gamma\le1$, leaving only branches at $i$.

\paragraph*{\textbf{Inserting a vertex.}} For the converse comparison insert $i$ at the first edge $e=jy$. With $P_e=P_{-e}w_{ij}w_{iy}$ the unrestricted integral of $P_e|\mathfrak b|^2$ is $H_{h+1}$. Coincidences $i=j,y$ drop a loop and a duplicate mass $\le1$. For $h=2,i=k$ sum $w_{kl}^2$ in $l$ and retain $w_{jk}$. This costs $CS_h$. If $|z_e|\ge1$, use $P_e\le2P a_j$. For $h=2,a_k>1$, drop $w_{lk}$, insert $2w_{ik}\ge1$ and sum $w_{il}$ in $l$. Both costs are $O(S_h)$. Otherwise $\Gamma\le2+a_j+a_y$ and $P_e\le4\Gamma|V_e|^2$ by cancellation. Thus $H_{h+1}\le C(I_h+S_h)$. Since the rates lie in $[\lambda_*,1]$, we have proved
\[
 \LL H_h\ge c\lambda_* I_h-C_\eta S_h-C\eta H_{h+1}.
\]
Choosing $\eta$ sufficiently small proves \eqref{higher} and finishes the proof of Lemma~\ref{pathlemma}.\hfill$\square$

\subsection{Time averages}
For the fixed profile $F=f$ we first deduce
\begin{equation}\label{time}
 \int_0^{T/2}\E(J+H_1+H_2+H_3)\,dt
 \le C\left(\E W(0)+\int_0^T\E W_{\rm fr}\,dt\right).
\end{equation}
Indeed integrating the first inequality of \eqref{first} controls $\int_0^T\E H_0\,dt$. Use $J\le H_0+4W_{\rm fr}$ and integrate the inequalities for $\LL J,\LL H_1,\LL H_2$ with weights $(1-t/T)^k$, $k=1,2,3$, respectively. Integration by parts gives a nonpositive initial term and at most $k/T$ times the preceding weighted integral. All these observables are bounded at fixed volume, and the weights are at least $1/8$ on the first half.

From now on use the rescaled profile and the average
\[
 F=f/r,\quad x_{ij}=F_j-F_i,\quad \mathcal J_F=[F,U],\quad
 D_*=\sum_{i\in S}d_i,\qquad \M(X)=\frac2T\int_0^{T/2}\frac{r^2}V\E X\,dt .
\]
By \eqref{sandwich}, \eqref{clock} and \eqref{time} we have
\begin{align}
 2\sigma(m_{b_+})\le\M(W)&\le2Y,\quad \M(D_*+\sum p_{ij}|x_{ij}|^3)\le CY,\notag\\
 \M(W_{\rm fr})&\le CY K^{-12},\qquad \M(J+H_1+H_2+H_3)\le CY/T.\label{avg}
\end{align}
We detail the frozen-row estimate needed on the right of \eqref{time}. Use \eqref{driftrow}. Beyond distance $a=K^{12}r$ use \eqref{clock}. By \eqref{floor}, nearer floor pairs cost $Ca^2P_0/b_+^2$ after normalisation. Cover the strips by $O(V/(ab_+))$ squares of radius $a$. On each use $(f-f_o)/a$ about its centre through radius $2a$, cut off linearly to zero at $3a$. Each mean energy is $O(P_0)$ by monotonicity and \eqref{profileinit}, so the normalised cost is $CP_0a/b_+$. Since $r\le b_+/K^{40}$ the frozen bound holds throughout both halves. Apply \eqref{time} to the fixed profile $f$ (each quadratic test then gains $r^2$), using $TK^{-12}\le1$.

\subsection{Rectangles of bounded mass}
Two features of the localisation will matter. We need control of the total mass in the column set, and we need an operator norm bound for the commutator. The latter is why we retain whole rectangles of entries, as in Figure~\ref{fig:block}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}[scale=.61]
 \fill[ring!20] (1,1) rectangle (4,4);
 \fill[inner!35] (2,2) rectangle (3,3);
 \draw[navy!42,step=1] (0,0) grid (5,5);
 \draw[ring!70!black,thick] (1,1) rectangle (4,4);
 \draw[inner,thick] (2,2) rectangle (3,3);
 \node at (2.5,2.5) {$D$};
 \node[ring!45!black] at (2.5,3.5) {$D^+$};
\end{scope}
\draw[navy,->,thick] (3.6,1.52)--(7.45,1.52);
\node[above,navy] at (5.52,1.6) {Rows in $D\cap S$};
\node[below,navy] at (5.52,1.44) {Columns in $D^+\cap S$};
\begin{scope}[xshift=8.1cm]
 \fill[ring!12] (.7,0) rectangle (3.5,3.05);
 \fill[inner!17] (0,1.1) rectangle (4.2,1.95);
 \draw[navy] (0,0) rectangle (4.2,3.05);
 \draw[ring!70!black] (.7,0)--(.7,3.05) (3.5,0)--(3.5,3.05);
 \draw[inner] (0,1.1)--(4.2,1.1) (0,1.95)--(4.2,1.95);
 \filldraw[fill=navy!85,draw=navy] (.7,1.1) rectangle (3.5,1.95);
 \node[white] at (2.1,1.525) {$X_D$};
 \node[ring!40!black] at (2.1,2.5) {$S_D$};
 \node[inner] at (.35,1.525) {$I_D$};
\end{scope}
\end{tikzpicture}
\caption{A box and its eight neighbours determine a block of $[F,U]$. The indices on each axis have been grouped for display. Distinct blocks have disjoint row sets, while a column belongs to at most nine blocks.}\label{fig:block}
\end{figure}

Fix $\gamma>0$, then $R$ sufficiently large, and take $K$ large enough that $Rr\le N/10$ throughout. At each observation time partition the torus into boxes $D$ of side lengths between $h=Rr$ and $2h$ by dividing each cycle into nearly equal integer intervals (take $\lfloor N/(1.5h)\rfloor$ intervals). Let $D^+$ add one layer of boxes. For each box put $I_D=D\cap S$, $S_D=D^+\cap S$, $X_D=\mathcal J_F|_{I_D\times S_D}$. We can select boxes so that, extending their blocks by zero,
\begin{equation}\label{boxes}
 \M\norm{\mathcal J_F-\sum_D X_D}_{\HS}^2\le\gamma Y,\qquad
 \sum_{S_D}d_i\le C_{\gamma,R}Y,\quad \norm{X_{D,\alpha}}\le CR
\end{equation}
for each component $\alpha$. The last bound follows by subtracting a constant from $F$ on $D^+$. 

\paragraph*{\textbf{Controlling large local energies.}} Fix the observation time $t$ and its partition. Follow this deterministic family of boxes from the initial field up to $t$, discarding boxes only at $t$. Use $\chi_D=(1-\dist(\cdot,D^+)/h)_+(f-f_{o_D})/h$ with $o_D$ a corner. For $\Phi(z)=(z-C_2Y)_+^2$, the initial $(r^2/V)\E\sum\Phi(Q(\chi_D))$ is $O(K^2(b/h)^2)$ by \eqref{spread}. By \eqref{profilecost} and \eqref{massbudget}, preparation adds before normalisation at most
$C\sum_{s'}VY(s')^{-2}(s'/h)^4\le CVYr_0^2/h^4$.
By \eqref{profilecost} the clocks add at most $C\int_0^t VY r(v)h^{-3}dv\le CVYr/h^3$ by \eqref{clock} and $\min(q_i/h^2,1)^2\le q_i^{3/2}/h^3$. Thus the normalised excess sum is $O(Y)$.

\paragraph*{\textbf{Discarding boxes.}} Pairs beyond $D^+$ cost $CY/R$ by the third moment and frozen endpoints cost $CYK^{-12}$ by symmetry. Discard boxes with $S_D$-mass above $C'Y$. Their normalised expected count is at most $C/C'$ by overlap and \eqref{clock}. The contribution of $I_D\times S_D$ to $W$ is at most $2R^2Q(\chi_D)$, so Cauchy--Schwarz with the excess bound costs $C_R Y(1/C'+1/\sqrt{C'})$. Choose $C'$ large. This proves \eqref{boxes}.

\section{An entropy estimate for two neighbours}\label{entrsec}
For two independent jumps from $i$ to $j,k$ we want to rule out an opposite weight $w_{jk}$ much smaller than both incident weights. We use a truncated logarithm with estimates uniform in the truncation level.
For $1\le L_0\le T$ put
\[
 \varphi(u)=\log\frac{1+u}{e^{-L_0}+u},\quad \varphi_{jk}=\varphi(u_{jk}),\qquad
 \mathcal H=\sum_{jk}\rho_{jk}^2p_{jk}\varphi_{jk}.
\]
We keep the distances in $\mathcal H$ unscaled, so its variation comes entirely from halvings. The function $\varphi$ is decreasing and $e^{-\varphi(u)}=w(u)+e^{-L_0}(1-w(u))$, where $w(u)=u/(1+u)$.

\subsection{Two laws on the circle}\label{circlestep}
Recall the one-site notation of \eqref{normalized}. Write $\E_*$ for expectation with density $|t|^2/\E_i|t|^2$ relative to the circle law. We claim
\begin{equation}\label{logs}
 |\E_i\log r_j|+\E_i(\log r_j)^2\le Cda_j,\qquad
 \E_*\left|\log\frac{r_j}{1+a_j}\right|\le C .
\end{equation}
Put $a=a_j$, $\kappa=\mathfrak a_i$. Up to rotation,
$\eta=(\ell/d)t-\bar\kappa=(1-\bar\kappa\zeta)/(\zeta-\kappa)$
is uniform under the tilt and has Poisson law at $p$ under $\E_i$, with $1-|p|^2=\ell$. Indeed the tilt is the Poisson law at $\kappa$ and the map is a disk automorphism in $\bar\zeta$.
Rotate so that $r_j=m+(da/\ell)\Re\eta=|F(\eta)|^2$, where $F(z)=A+Bz$, $A\ge B\ge0$. This factorisation exists by positivity. Since $\E_i r_j=1$,
\[
 |F(p)|^2=1-\ell B^2,\qquad \ell B^2\le\ell AB=da/2\le1/2.
\]
Thus $\E_i\log r_j=\log|F(p)|^2=O(da)$. The real and imaginary parts of $\log F$ have equal variance by the mean-value property for its square, so
\[
 \operatorname{Var}_i(\log r_j)=4\operatorname{Var}_i(\arg F)
 \le C\E_i|F(\eta)-F(p)|^2=C\ell B^2.
\]
Here $F$ lies in the right half-plane and $|F(p)|\ge1/\sqrt2$. For $A=B$ use radial limits, with bounded arguments and Fatou's lemma for the second moment. Finally $A^2\asymp1+a$ by $2AB=da/\ell$ and $|F(p)|\asymp1$. Under the tilt $\log|F/A|$ has mean zero by Jensen's formula and is bounded above by $\log2$, proving \eqref{logs}.

\subsection{The entropy of one edge}
Write $u=u_{jk}$, $a=a_j$, $b=a_k$, $m_{jk}=\min(\varphi_{jk},\varphi_{ij}+\varphi_{ik})$. We claim, also for endpoints equal to $i$,
\begin{equation}\label{entropyedge}
 \frac{\E_i(p'_{jk}\varphi'_{jk})}{s_js_kd_jd_k}
 \ge u\varphi(u)+\frac{d^2}{\ell}ab\,m_{jk}-Cd[ab+u(a+b)].
\end{equation}
Set $z=z_{jk}$, $y=-t\alpha_j\alpha_k$, $L'=\log r_j+\log r_k$, and $\Phi_l(z)=|z|^2 \varphi(|z|^2e^{-l})$. The expression being averaged is $\Phi_{L'}(z+y)$. For every fixed $l$,
\[
 \Phi_l(z+y)\ge\Phi_l(z)+D\Phi_l(z)y+|y|^2 \varphi((u+|y|^2)e^{-l})-C|y|^2 .
\]
Indeed $|q\varphi'(q)|\le1$, $|q^2\varphi''(q)|\le2$, so the real Hessian is $2\varphi(|z|^2 e^{-l})I+O(1)$. Integrate along the segment, where the squared modulus is at most $2(u+|y|^2)$, and use monotonicity and the logarithmic Lipschitz bound on $\varphi$.

Apply this with $l=L'$. Since $\partial_l\Phi_l(z)|_{l=0}=-u^2\varphi'(u)$, $|\partial_l^2\Phi_l(z)|\le Cu$ and $\|\partial_l D\Phi_l(z)\|\le C\sqrt u$, we obtain
\[
 \begin{aligned}
 \E_i\Phi_{L'}(z)&\ge u\varphi(u)-Cu\big(|\E_i L'|+\E_i|L'|^2\big),\\
 \E_i[D\Phi_{L'}(z)y]&\ge-C\sqrt u\,\E_i(|y||L'|),
 \end{aligned}
\]
using $\E_i y=0$. By \eqref{logs}, $|\E_i L'|+\E_i|L'|^2\le Cd(a+b)$, and $\E_i|y|^2=d^2ab/\ell\le dab$. Cauchy--Schwarz and Young's inequality give the error in \eqref{entropyedge}.

In the last $\varphi$ use the tilted law since the multiplier is $|y|^2$. By \eqref{logs} replacing $r_jr_k$ by $(1+a)(1+b)$ costs $O(1)$ in tilted mean. The resulting argument is at most $u+4w(a)w(b)$, where $w(q)=q/(1+q)$. Since $e^{-\varphi(q)}=e^{-L_0}+(1-e^{-L_0})w(q)$, subadditivity of $w$ gives
$e^{-\varphi(u+4w(a)w(b))}\le e^{-L_0}+w(u)+4w(a)w(b)\le6e^{-m_{jk}}$. This proves \eqref{entropyedge}.

\subsection{The gain on a triangle}
Let $\pi_i(j)=p_{ij}/d_i$, and sample $j,k$ independently from this row, including frozen sites. Define
\[
 G_{ijk}=(m_{jk}-\max(\varphi_{ij},\varphi_{ik}))_+,\qquad
 \mathcal D=\sum_{i\in S}d_i\E_{\pi_i^{\otimes2}}
 |x_{ij}-x_{ik}|^2G_{ijk}.
\]

\begin{proposition}\label{entropyprop}
For $1\le L_0\le T$ we have $\M(\mathcal D)\le CY$, with $C$ independent of $Y,T,L_0$.
\end{proposition}
\begin{proof} Put $X_j=f_j-f_i$, $s_i^*=\sum n_j=\ell/2$, $\mu_i(j)=n_j/s_i^*\asymp\pi_i(j)$. Multiply \eqref{entropyedge} by $s_js_kd_jd_k\rho_{jk}^2$ and sum. The old term loses $\sum p_{ij}|X_j|^2 \varphi_{ij}$, the gain has coefficients $n_jn_k/\ell$, so the main lower bound for $\E_i(\mathcal H'-\mathcal H)$ is
\[
 \tfrac{s_i^*}{2}\E_{\mu_i^{\otimes2}}
 [|X_j-X_k|^2m_{jk}-|X_j|^2\varphi_{ij}-|X_k|^2\varphi_{ik}].
\]
The errors summed in $i$ cost at most $CQ(f)$. For the weight $p_{ij}p_{ik}/d_i$, use $\rho_{jk}^2\le2|X_j|^2+2|X_k|^2$. For $p_{jk}p_{ij}/d_j$, sum first in $i$ and use $\sum_i p_{ij}=d_j$. The remaining weight is symmetric to this one.

Put $M_{jk}=\max(\varphi_{ij},\varphi_{ik})$. We may replace $m_{jk}$ by $M_{jk}+G_{ijk}$ within the same error. Indeed, in \eqref{entropyedge}, $|q\varphi'(q)|\le1$ gives
\[
 ab(M_{jk}-m_{jk})_+\le ab\big(\log_+(u/a)+\log_+(u/b)\big)\le u(a+b)
\]
for $ab>0$, and the gain vanishes otherwise.
Expanding the $M_{jk}$ contribution and dropping two nonnegative terms leaves $-2X_j\cdot X_k M_{jk}$. Independence gives
\[
 \E_{\mu_i^{\otimes2}} X_j\cdot X_k M_{jk}
 =L_0|\E_{\mu_i} X_j|^2-\int_0^{L_0}|\E_{\mu_i}(X_j\id_{\varphi_{ij}<v})|^2\,dv
\]
by writing the maximum as $L_0$ minus the integral of both indicators. Since $s_i^*\E_{\mu_i}X_j=-rb_i/4$, the loss costs $CL_0r^2 H_0$ after summation. Use $\lambda_*$ on gains and one on losses. Since the distances in the entropy are fixed, the generator identity and \eqref{clock} give
\[
 \frac1V\frac{d}{dt}\E\mathcal H\ge
 c\,\frac{r^2}{V}\E\mathcal D-CY-CL_0\frac{r^2}{V}\E H_0.
\]
Integrating over $[0,T/2]$ and using $0\le\E\mathcal H\le L_0VY/2$ gives
\begin{equation}\label{entropy}
 \M(\mathcal D)\le C(Y+L_0Y/T+L_0\M(H_0))\le CY
\end{equation}
by \eqref{avg} and $H_0\le J$.
\end{proof}

\section{Recovering the energy}\label{conclude}
We now prove Proposition~\ref{oneagain}. The argument has two steps. First we discard edges with large density. On the remaining edges the entropy estimate gives a test of positive mean energy. We then bound the same test by the path sums of Lemma~\ref{pathlemma}.

\subsection{Localising the commutator}
Assume for contradiction that $\sigma(m_{b_+})\ge\delta Y$. Constants may now depend on $\delta$. For retained rectangles abbreviate $A_D=A|_{I_D\times S_D}$, $B_D=B|_{S_D\times S_D}$. Then
\begin{equation}\label{prod}
 X_D=-B|_{I_D\times S_D}-2\ii A_D B_D+Z_D,\qquad
 \M\sum_D\norm{Z_D}_{\HS}^2\le CY(R^{-1}+K^{-12}).
\end{equation}
Indeed $\mathcal J_F=-UB$. Keep in $A,\mathcal J_F$ all $D\times D^+$ including discarded boxes and frozen sites, obtaining $\widetilde A,\widetilde J$. By bounded overlap and subtracting constants on each box, $\norm{\widetilde A}\le9$, $\norm{\widetilde J_\alpha}\le CR$. Off these rectangles $|x_{ij}|\ge cR$, so the averaged squared Hilbert--Schmidt errors are at most $CY/R^3,CY/R$ respectively by \eqref{avg}. Write $(A-\widetilde A)B=-(A-\widetilde A)U^*((\mathcal J_F-\widetilde J)+\widetilde J)$, using the operator bound on the left factor in the first term and on the right in the second. Intermediate frozen rows cost at most $81W_{\rm fr}$ before the constant multiplier. This proves \eqref{prod}.

For $0<a\le1$ we have the following two bounds, summed over retained boxes with $i\in I_D$, $j,k\in S_D$,
\begin{align}
 \sum_{D,i,k}|X_{ik}||B_{ik}|&\le C_{\gamma,R}\sqrt{YD_*H_1},\label{pairbound}\\
 \sum_{D,i,j,k:\ u_{ij}\ge a\ {\rm or}\ u_{ik}\ge a}|X_{ik}||A_{ij}||B_{jk}|
 &\le C_{\gamma,R,a}\sqrt{YD_*H_2}.\label{triplebound}
\end{align}
Here $X_{ik}$ denotes the corresponding entry of $X_D$. Use $|X_{ik}|\le CR\sqrt{p_{ik}}$ and $\sum_{k\in S_D}p_{ik}/w_{ik}\le(1+C_{\gamma,R}Y)d_i$, since $p_{ik}/w_{ik}=p_{ik}+d_id_k$ for nonzero entries. With $u_{ik}\ge a$ the sum is at most $(1+1/a)d_i$. Take Cauchy--Schwarz factors $\sqrt{w_{ik}}|B_{ik}|$ and $\sqrt{d_i w_{ij}w_{ik}}|B_{jk}|$ respectively. In the second complementary square sum first in $j,k$, using the restricted sum on at least one side. The row sets are disjoint. Both averages are therefore $O_{\gamma,R,a}(Y\sqrt{Y/T})$. Pairing \eqref{prod} with $X_D$ restricted to $u_{ik}\ge a$ gives
\begin{equation}\label{large}
 \M\sum_{D,i,k:u_{ik}\ge a}|X_{ik}|^2
 \le CY(R^{-1/2}+K^{-6})+C_{\gamma,R,a}Y\sqrt{Y/T}.
\end{equation}
The first coefficient is absolute by Cauchy--Schwarz and $\M(W)\le2Y$.

\subsection{A weight on triangles}
Write $\int a\,d\zeta=\M\sum_{i\in S}d_i a(i)$ and $d\nu'=d\zeta\,\pi_i(dl)\pi_i(dk)$. For $x=x_{il}$, $y=x_{ik}$ let $s=\min(|x|,|y|,|x-y|)$ be the shortest side of the triangle. By \eqref{avg}, $\int |x|^2d\nu'=\M(W-W_{\rm fr})/4\ge c_\delta Y$ for large $K$, while the zeroth and third moments are $O(Y)$. Hence $\int |x|d\nu'\ge c_\delta Y$ by Cauchy--Schwarz. Independence gives
\[
 \int (|x||y|-x\cdot y)\,d\nu'
 =\int(\E_{\pi_i}|x|)^2d\zeta-\tfrac1{16}\M(H_0)\ge c_\delta Y
\]
by \eqref{driftrow}, Cauchy--Schwarz and \eqref{avg} for large $T$. The integrand is at most both $2|x||y|$ and $|x-y|^2/2$, hence at most $2s(|x|+|y|)$. Thus $\int s^2d\nu'\ge c_\delta Y$.

Take $L_0=\log T$, $\eps=1/T$ and, as in Figure~\ref{fig:triangle}, put
\[
 c_l(i,k)=\min(w_{il},w_{lk}+\eps),\qquad
 \mathcal E=\sum_D\sum_{i\in I_D,\,l,k\in S_D}d_l c_l(i,k)|X_{ik}|^2.
\]
Since $\sum_l d_l c_l(i,k)\le1$, we have $\M(\mathcal E)\le2Y$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,pt/.style={circle,fill=navy,inner sep=2.2pt}]
\foreach \x in {0,7.2}{
\begin{scope}[xshift=\x cm]
 \coordinate (a) at (1.6,0);
 \coordinate (b) at (3.3,1.65);
 \coordinate (c) at (5,0);
 \ifdim\x pt=0pt
 \draw[navy,thick,->,shorten >=3pt] (a)--node[above left] {$\pi_i(l)$} (b);
 \draw[navy,thick,->,shorten >=3pt] (a)--node[below] {$\pi_i(k)$} (c);
 \draw[inner,dashed,thick] (b)--node[above right] {$w_{lk}$} (c);
 \else
 \draw[ring!65!black,very thick] (0,0)--node[below] {$w_{ji}$} (a)--node[above left] {$w_{il}$} (b)--node[above right] {$w_{lk}$} (c);
 \draw[navy!55,dashed] (a)--(c);
 \node[pt,label=below:$j$] at (0,0) {};
 \draw[inner,thick] (0,-.53) to[bend right=15] node[below] {$|B_{jk}|^2$} (5,-.53);
 \fi
 \node[pt,label=below:$i$] at (a) {};
 \node[pt,label=above:$l$] at (b) {};
 \node[pt,label=below:$k$] at (c) {};
\end{scope}}
\draw[navy,thick,->] (5.75,.48)--(6.85,.48);
\end{tikzpicture}
\caption{Two jumps from $i$ form a triangle. On the selected triangles the entropy estimate gives a lower bound on $w_{lk}+\eps$ along the dashed side. On the right the three solid edges give the weight $w_{ji}w_{il}w_{lk}$ in $H_3$, with internal masses $d_i d_l$.}\label{fig:triangle}
\end{figure}

By symmetry retain $\varphi_{il}\ge \varphi_{ik}$ at a cost of at most half the $s^2$ integral. Discarding $G_{ilk}>B_*$ costs at most $CY/B_*$ by \eqref{entropy} since $s\le|x-y|$. Fix $B_*$ large depending only on $\delta$, and set $a_0=e^{-B_*}/4$. Restrict further to both jumps in retained rectangles with $u_{il},u_{ik}<a_0$. By $s\le\min(|x|,|y|)$, \eqref{boxes} and \eqref{large}, this costs at most
$CY(\gamma+R^{-1/2}+K^{-6})+C_{\gamma,R,a_0}Y\sqrt{Y/T}$,
leaving at least $c_\delta Y$ with the choices below.

For $T\ge4e^{B_*}$ we have $\varphi_{ik}>B_*$, so $G_{ilk}\le B_*$ forces $\varphi_{lk}\le \varphi_{il}+B_*$. Hence
\[
 w_{lk}+\eps\ge e^{-\varphi_{lk}}\ge e^{-B_*}w_{il},\qquad
 c_l(i,k)\ge e^{-B_*}u_{il}/2.
\]
Both neighbours lie in the same $S_D$. Since $d_lu_{il}=\pi_i(l)$ and $|X_{ik}|^2=4p_{ik}|y|^2\ge4p_{ik}s^2$, integration gives $\M(\mathcal E)\ge c_3Y$ with $c_3$ depending only on $\delta$.

\subsection{The upper bound from three edges}
Pair \eqref{prod} entrywise with $X_{ik}$ weighted by $\sum_{l\in S_D}d_l c_l(i,k)\le1$. By Cauchy--Schwarz, \eqref{pairbound} and \eqref{triplebound}, the error, the first $B$ term and the part of $A_DB_D$ with $u_{ij}>1$ together cost at most
$CY(R^{-1/2}+K^{-6})+C_{\gamma,R}Y\sqrt{Y/T}$ after averaging.

Write $A'_{ij}=A_{ij}\id_{u_{ij}\le1}$. For fixed $D,j,l$ and one component, use
$\min(a,b)=\int_0^\infty\id_{t<a}\id_{t<b}\,dt$.
Applying $\|X_D\|\le CR$ at each $t$ and Cauchy--Schwarz in $t$ gives
\[
 \left|\sum_{i,k}c_l(i,k)\overline{X_{ik}}A'_{ij}B_{jk}\right|
 \le CR\left(\sum_i w_{il}|A'_{ij}|^2\right)^{1/2}
       \left(\sum_k(w_{lk}+\eps)|B_{jk}|^2\right)^{1/2}.
\]
The first sum is at most $2d_j b_l(j)$, where $b_l(j)=\sum_{i\in I_D}d_i w_{ji}w_{il}$. Now
\[
 \sum_{D,j,l}d_ld_j\le C_{\gamma,R}YD_*,\qquad
 \sum_{D,j,l,k}d_l b_l(j)(w_{lk}+\eps)|B_{jk}|^2\le H_3+\eps W .
\]
The first bound follows from \eqref{boxes} and bounded overlap. For the second, the row sets $I_D$ are disjoint, so the term with $w_{lk}$ is bounded by $H_3$. In the $\eps$-term, summing first in $l$ and then in $i$ gives
\[
 \eps\sum_{D,j,l,k}d_l b_l(j)|B_{jk}|^2
 \le\eps\sum_{j,k}|B_{jk}|^2\sum_{i\in S}d_i w_{ji}
 \le\eps W .
\]
Thus $\M(H_3+\eps W)\le CY/T$ by \eqref{avg}, since $\M(W)\le2Y$. Cauchy--Schwarz in the remaining variables gives
\[
 c_3Y\le\M(\mathcal E)\le CY(R^{-1/2}+K^{-6})+C_{\gamma,R}Y\sqrt{Y/T}.
\]
Choose $\gamma$ small and $R$ large, then $A_\delta$ and $K$ large. This ensures the preceding lower bound and makes the right side less than $c_3Y$ since $T\ge8A_\delta Y\log 8$. This proves Proposition~\ref{oneagain}.\hfill$\square$

\subsection{The total length}
\begin{proof}[Proof of Theorem~B]
Fix $s$ and take $0<\delta<1/2$ so that $2\delta<\varepsilon_0(s)$ in Section~\ref{sec:decay}. Choose $K$ to be the least power of $8$ above $C_\delta(P_0+\tau)$ with $C_\delta$ sufficiently large. Start with the least power $b_0$ of $8$ above $wK^{40}$, so $\sigma(m_{b_0})\le P_0$ by monotonicity and \eqref{initial}. For $Y_j=2^{-j}P_0\ge1$ apply Proposition~\ref{oneagain} with $b=b_j$, $Y=Y_j$ to define $b_{j+1}=b_+$. For the last such $j$ we have $1\le Y_j<2$, and hence $\sigma(m_{b_{j+1}})\le 2\delta$.

All the scales can be fixed in advance. Indeed the last side length $b_{\rm end}$ satisfies
\[
 \log b_{\rm end}
 =\log b_0+\sum_{j:Y_j\ge1}\left(48\log K+
                \lceil A_\delta Y_j\rceil\log 8\right).
\]
Since $b_0\le 8wK^{40}$ and $\sum_jY_j\le 2P_0$, we obtain
\begin{equation}\label{endlength}
 \log b_{\rm end}\le \log(1/\bar g)+C_\delta'\big(P_0+(1+\log P_0)\log K\big).
\end{equation}
This is at most $K^3$ by the choice of $K$, increasing its constant if needed. All earlier sides divide $b_{\rm end}$.

First work on sufficiently large tori whose side is divisible by $b_{\rm end}$. Lower the remaining strips to the constant $\nu=\nu_{b_{\rm end}}$. Then $\sigma(\nu)\le 2\delta$.
To remove the divisibility condition, for fixed $\nu$ the conductivity at constant absorption converges as $N\to\infty$, uniformly in $E$. In fact Lemma~\ref{locality} approximates it by $\E\widehat e_0$ with an error tending to zero as $a\to\infty$, uniformly for $N>8a$. For fixed $a$ the restricted resolvent has the same law for all these $N$, and the squared chord lengths converge uniformly on the finite square to the squared Euclidean lengths. Ward's identity bounds the error from this replacement uniformly in $E$. This proves the asserted convergence by the Cauchy criterion.

Consequently $\sigma(\nu)\le\varepsilon_0(s)$ on all sufficiently large tori. For fixed $g,s$ only finitely many scales $b_{\rm end}$ are possible by \eqref{endlength}, so this volume requirement is uniform in $E$.

Section~\ref{sec:decay} gives $\xi=C_s/\nu\le 2C_s b_{\rm end}^2$. Since $K\le C_s(P_0+\tau)$, we have $(1+\log P_0)\log K\le C_s(P_0+\tau)$ by Young's inequality and $\log^2\tau\le C\tau$. Now $P_0=C_0(1+d(E)/\bar g)$ and $P_0\le 5C_0/\bar g$.
Increasing $C_s$ first gives the energy-dependent bound and then
the uniform one, using $\tau\le 1/\bar g$. For $d(E)\le\bar g$, $P_0$ is bounded, so \eqref{endlength} gives $b_{\rm end}\le C_s\bar g^{-1}\tau^{C_s}$, as asserted.
\end{proof}

\section*{Acknowledgements}
The adaptation of \cite{OAI} to the Lloyd model, including the arguments of Part~\ref{part2}, and the text of this note were developed with substantial assistance from the AI models Claude (Anthropic), ChatGPT (OpenAI) and Gemini (Google). The author is responsible for the content. The author is supported in part by the Or programme of the ISF under agreement number 4101/25.


\begin{thebibliography}{99}
\bibitem{AALR} E.~Abrahams, P.~W.~Anderson, D.~C.~Licciardello, T.~V.~Ramakrishnan, \href{https://doi.org/10.1103/PhysRevLett.42.673}{Scaling theory of localization: absence of quantum diffusion in two dimensions}, \emph{Phys. Rev. Lett.} 42 (1979), 673--676.
\bibitem{AENSS} M.~Aizenman, A.~Elgart, S.~Naboko, J.~H.~Schenker, G.~Stolz, \href{https://doi.org/10.1007/s00222-005-0463-y}{Moment analysis for localization in random Schr\"odinger operators}, \emph{Invent. Math.} 163 (2006), 343--413.
\bibitem{AM} M.~Aizenman, S.~Molchanov, Localization at large disorder and at extreme energies: an elementary derivation, \emph{Comm. Math. Phys.} 157 (1993), 245--278.
\bibitem{Anderson} P.~W.~Anderson, \href{https://doi.org/10.1103/PhysRev.109.1492}{Absence of diffusion in certain random lattices}, \emph{Phys. Rev.} 109 (1958), 1492--1505.
\bibitem{FS} J.~Fr\"ohlich, T.~Spencer, \href{https://doi.org/10.1007/BF01209475}{Absence of diffusion in the Anderson tight binding model for large disorder or low energy}, \emph{Comm. Math. Phys.} 88 (1983), 151--184.
\bibitem{FMSS} J.~Fr\"ohlich, F.~Martinelli, E.~Scoppola, T.~Spencer, \href{https://doi.org/10.1007/BF01212355}{Constructive proof of localization in the Anderson tight binding model}, \emph{Comm. Math. Phys.} 101 (1985), 21--46.
\bibitem{Lloyd} P.~Lloyd, \href{https://doi.org/10.1088/0022-3719/2/10/303}{Exactly solvable model of electronic states in a three-dimensional disordered Hamiltonian: non-existence of localized states}, \emph{J. Phys. C} 2 (1969), 1717--1725.
\bibitem{LS} M.~Lohmann, S.~Sodin, \emph{The localisation length of the Lloyd--Anderson model on a strip}, preprint, 2026.
\bibitem{OAI} OpenAI, \href{https://github.com/openai/math/blob/main/preprints/Pure-Point-Spectrum-for-the-Two-Dimensional-Anderson-Model-at-Every-Positive-Disorder-September-23-2026/paper.pdf}{\emph{Pure-point spectrum for the two-dimensional Anderson model at every positive disorder}}, preprint, 23 Sept.\ 2026, \href{https://github.com/openai/math}{OpenAI Mathematics, family 261}.
\bibitem{Simon} B.~Simon, Schr\"odinger operators in the twenty-first century, in \emph{Mathematical Physics 2000}, Imperial College Press, London, pp.~283--288.
\bibitem{SW} B.~Simon, T.~Wolff, Singular continuous spectrum under rank one perturbations and localization for random Hamiltonians, \emph{Comm. Pure Appl. Math.} 39 (1986), 75--90.
\end{thebibliography}
\end{document}